\documentclass[11pt]{article}
\usepackage{arxiv}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,amsthm}
\usepackage{booktabs,microtype}
\usepackage[numbers]{natbib}
\usepackage{enumitem}
\usepackage{longtable,array}
\usepackage{listings}
\usepackage{url}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{needspace}
\hypersetup{pdftitle={Finite cyclic gradings of transitive quasinilpotent operators and their generated radical Banach algebras},pdfauthor={Jonathon Sendall},pdfsubject={Operator theory; constitutive constraints and relational organisation},pdfkeywords={invariant subspaces, cyclic grading, quasinilpotency, radical Banach algebra, Lean, constitutive constraints, relational organisation}}
\lstdefinestyle{lean}{
  basicstyle=\small\ttfamily,
  columns=fullflexible,
  keepspaces=true,
  breaklines=true,
  showstringspaces=false,
  literate={ℕ}{{$\mathbb{N}$}}1
           {∃}{{$\exists$}}1
           {∧}{{$\wedge$}}1
           {∀}{{$\forall$}}1
           {→}{{$\to$}}1
           {ω}{{$\omega$}}1
           {≠}{{$\ne$}}1
           {‖}{{$\Vert$}}1
           {≤}{{$\le$}}1
           {∈}{{$\in$}}1
           {∑}{{$\sum$}}1
}
\allowdisplaybreaks[2]
\renewcommand{\shorttitle}{\footnotesize Finite cyclic gradings of transitive quasinilpotent operators}
\renewcommand{\headeright}{}
\renewcommand{\undertitle}{Constitutive constraints and relational organisation}

\newcommand{\claimlabel}[1]{\textbf{#1.}\enspace}
\title{\upshape Finite cyclic gradings of transitive quasinilpotent operators and their generated radical Banach algebras}
\author{Jonathon Sendall}
\date{7 December 2026}
\begin{document}
\maketitle
\begin{abstract}

Which exact forms of relational organisation are compatible with the absence of proper nonzero closed invariant subspaces? Starting from the finite-block construction of Claude (Anthropic), we construct, for each integer $m \ge  2$, a nonzero quasinilpotent contraction $T$ on complex $\ell ^{2}$ and a unitary $U$ of exact order $m$ such that $UT = \omega TU$ for a primitive $m$th root of unity $\omega$, and $T$ has trivial closed invariant-subspace lattice. The eigenspaces of $U$ are infinite-dimensional orthogonal reducing sectors for $T^{m}$, with transitive restrictions. In particular, $m = 2$ gives counterexamples to the implications from intransitivity or reducibility of $T^2$ to intransitivity of $T$ discussed by Halmos and Pearcy. The nonunital norm-closed algebra generated by $T$ is commutative, radical and transitive. Its homogeneous components are the closed spans of positive powers in their congruence classes, and its fixed subalgebra is the algebra generated by $T^{m}$. The latter is not an ideal and has faithful sector representations. The lattice of closed invariant subspaces of $T^{m}$ has continuum cardinality. A separate theorem excludes strongly continuous unitary circle covariance of degree one for any nonzero transitive operator on this space. These results establish that the absence of independently invariant closed constituents under a generating action can coexist with exact relational organisation. Constituent existence, action-relative invariance and preservation of the organisational pattern are distinct: restricting the polynomial action changes the invariant-subspace lattice without changing the carrier or its topology. A paper-level rigidity proposition shows that, for a fixed operator, fixed covariance phase and realised finite order, the unitary sector decomposition is determined up to cyclic relabelling. The construction and specified corollaries are supported by a Lean 4 development and an independent proof-export check. We distinguish the adapted construction from its standard consequences and claim neither an independent solution of the original invariant subspace problem nor historical priority for the individual conclusions.

\end{abstract}


\section{Introduction}

The invariant subspace problem asks whether every bounded operator on a separable infinite-dimensional complex Hilbert space has a proper nonzero closed invariant subspace. The preprint of Claude (Anthropic) \cite[Theorem 1.1]{ref1} presents a negative answer on $\ell ^{2}$, accompanied by a Lean formalisation. We extend the construction in that preprint, not merely its existential conclusion. The imported proofs are deductive dependencies of the construction; their role is distinct from the question of wider mathematical acceptance, discussed in Section 8. Our question is which exact forms of internal organisation are compatible with transitivity, and how constraints on a generating action change the mathematical status of the constituents it relates.

The philosophical research problem is the following: under what conditions does the absence of independently invariant constituents remain compatible with exact relational organisation? Here ``independently invariant'' refers specifically to a closed linear subspace preserved by the generating action. We distinguish three levels: (1) the existence and distinguishability of constituents in a given carrier; (2) invariance of individual constituents under a specified action; and (3) preservation of an organisational pattern through maps relating the constituents. These predicates need not coincide. A decomposition can exist without being a decomposition into invariant subspaces for the generator, while the relations among its sectors can nevertheless satisfy an exact covariance condition.

The philosophical motivation can be stated without a metaphysical premise. First, a judgement of absence of invariant structure is determinate relative to its admissible constituents and preservation conditions. Secondly, for a fixed carrier and constituent class, absence of nontrivial constituents invariant under a larger family of transformations does not in general entail absence under a smaller family. Indeed the inclusion of transformation families reverses the inclusion of their invariant families. These are methodological observations, not claims of philosophical originality. The substantive constructive question is whether the absence of proper nonzero closed constituents invariant under the generating action can coexist with precise relations among differentiated constituents in the extreme infinite-dimensional case of transitivity. In finite complex dimension greater than one an eigenvector always supplies a proper invariant line. The present construction realises the coexistence in a setting in which the generating operator has no such stable closed part at all.

In particular, a grading need not be an invariant decomposition for the operator that moves between grades. We distinguish existence of constituents, invariance under a specified action and persistence of a relational pattern under that action. These distinctions are objective mathematical conditions, not changes of observer or assertions about physical time. We use constitutive constraints in this limited sense: the topology, class of subspaces, admitted transformations and relations that specify the mathematical structure being investigated. They do not constitute an ontological claim that the Hilbert space is generated by those constraints. The quantitative and algebraic results below supply exact tests of these distinctions, rather than metaphors for physical differentiation.

A historical precedent for relating structural properties to transformations is Klein's Erlangen programme \cite[\S\S1--2]{ref20}. Klein characterises geometrical properties by invariance under a transformation group and explains how fixing an additional element permits a restricted transformation group to determine a finer inquiry. Our setting is different: the actions generated by powers of $T$ are semigroup actions, not groups of geometric automorphisms, and preservation means subspace inclusion rather than equality. The methodological connection is the need to specify the transformations relative to which a structural judgement is made.

Mathematical structuralism provides a complementary context. Shapiro's account treats mathematical objects as positions within structures and distinguishes the common structural pattern from particular systems exemplifying it \cite{ref21}. Our comparison concerns different structured objects on the same Hilbert carrier, not different presentations of a single unchanged structured object. In philosophy of science, Ladyman's distinction between epistemological and metaphysical readings of structural realism, and his appeal to model-theoretic structure \cite[pp.~410--411, 415--416]{ref22}, sharpen a separate question: what does knowledge of specified structural relations warrant about the objects of a theory? Here we establish compatibility of mathematical predicates, not a claim that those predicates exhaust the nature of physical objects. The whole--part question is whether the mathematical characterisation of a whole by its generating action requires its constituents to be independently invariant. We answer that precise question negatively, without taking a position on metaphysical priority or imputing the contrary implication to structuralists.

Our approach is to impose finite cyclic covariance during the finite-block recursion, preserve the estimates responsible for the exclusion of closed invariant subspaces, and analyse the structure inherited by powers and norm-closed operator algebras. The same witnesses must realise all the main properties. Existence of unrelated examples would not establish their compatibility. In particular, for each prescribed finite order we obtain a transitive quasinilpotent contraction whose corresponding power has a reducing decomposition into infinite-dimensional sectors, each internally transitive.

There is a classical motivation for studying powers. Halmos \cite[p. 898]{ref2} asked, ``If $A^2$ is intransitive, is $A$ intransitive?'' He also recorded Pearcy's mixed question: ``if $A^2$ is reducible, is $A$ at least intransitive?'' In both formulations intransitivity means existence of a proper nonzero closed invariant subspace. These are distinct from the numbered inverse problem in that paper. Read \cite{ref3,ref8} supplies Banach-space precedents. Foias, Jung, Ko and Pearcy \cite{ref4} investigate transitivity of a block square root with off-diagonal entries $I$ and $S$ and square $S\oplus S$. Our approach does not infer transitivity of this block operator from transitivity of arbitrary $S$. Contino and Gallardo-Gutiérrez \cite{ref5} distinguish pure powers from powers with nonzero shifts in the quasinilpotent setting. The order-two instance of our construction gives negative examples for the two square questions, without asserting precedence or resolving the general block-square-root problem.

Recent work by Badea \cite{ref6} and Nayak \cite{ref7} also obtains quasinilpotence from the Anthropic construction. Tradacete \cite{ref11} studies compatibility with positivity on $L^{2}[0,1]$. Our emphasis is on the graded recursion and the simultaneous realisation of the resulting sector and algebra structures, not quasinilpotence alone. The full relationship with those contemporary refinements requires further comparison. Fourier methods for singly generated radical operator algebras have an established precedent in Peters \cite{ref12}, and the continuous symmetry question belongs to the literature on circular operators \cite{ref13,ref14}.

We use transitive for an operator if its only closed invariant complex linear subspaces are zero and the whole space, and for an algebra if its common closed invariant-subspace lattice is trivial. Neither usage asserts density of a single orbit without taking linear combinations. Transitivity implies irreducibility in the reducing-subspace sense, but the converse fails: the unilateral shift is irreducible and not transitive. The algebras studied here are norm-closed and nonunital unless specified otherwise, not weakly closed commutants. In particular, transitivity of the commutant $\{S\}^{\prime}$ does not entail transitivity of $S$; $T^m$ below is an example.

The construction-specific contribution of this work is the realisation of prescribed finite cyclic covariance within a transitive Hilbert-space construction, preserving both the analytic exclusion mechanism and quantitative quasinilpotence. This supplies a common witness for the sector, power and radical-algebra properties established below. The homogeneous decomposition, Fourier projections and block-diagonal norm recovery employ established mathematical machinery; their significance here lies in their simultaneous realisation within the constructed transitive example. The philosophical investigation directs the selection of these simultaneous mathematical properties: the construction is part of the argument answering that investigation, rather than an illustration appended to it.

The paper states the principal existence theorem in Section 2 and gives the grading-compatible construction and quantitative limit proof in Section 3. Section 4 examines the sectors, powers and restriction of the polynomial action. Section 5 develops the generated algebra, exact homogeneous decomposition and norm recovery. Section 6 gives the circle obstruction. Section 7 discusses the scope and provenance of the contribution, Section 8 records its formal proof correspondence and reproducibility, Section 9 develops the philosophical implications, and Section 10 draws the structural conclusions.

\section{Notation and principal theorem}

Let $H = \ell ^{2}(\mathbb{N}; \mathbb{C})$, and let $B(H)$ denote the bounded complex-linear operators on $H$, with multiplication $ab(x) = a(bx)$. Write $I$ for the identity. All closures of operator spaces are in operator norm, and closures of vector subspaces are in Hilbert norm. Let $\operatorname{Lat} (T)$ be the closed invariant-subspace lattice of $T$. A subspace reduces an operator when both it and its orthogonal complement are invariant. A hyperinvariant subspace is invariant under every operator commuting with $T$. A quasiaffinity is an injective bounded linear map with dense range; quasisimilarity means the existence of intertwining quasiaffinities in both directions.

For a bounded operator $T$, set

\[
\begin{gathered}
A_{T} = \overline{\operatorname{span}\{T^{n} : n \ge  1\}},\\
B_{T} = \overline{\operatorname{span}\{I, T, T^{2}, \ldots \}}.
\end{gathered}
\]

The first is the smallest norm-closed nonunital complex subalgebra containing $T$, and the second is its unital counterpart. For a finite grading $U$ with $UT = \omega TU$, write

\[
\begin{gathered}
H_{j} = \ker (U - \omega ^{j} I),\\
F = \{a \in  A_{T} : Ua = aU\},\\
A_{j} = \{a \in  A_{T} : Ua = \omega ^{j} aU\}   (0 \le  j < m).
\end{gathered}
\]

The symbol $J(B_{T})$ denotes the Jacobson radical of $B_{T}$; it is identified with its image under the inclusion $B_{T} \subset  B(H)$. We never identify it with the radical of the ambient algebra $B(H)$.

\par\medskip\noindent\claimlabel{Theorem 2.1}(Prescribed finite cyclic grading and generated algebra). For every integer $m \ge  2$ there exist a primitive $m$th root of unity $\omega$ and operators $T,U$ on $H$ with the following simultaneous properties.

\par\smallskip\noindent\textup{(i)}\enspace $T$ is a nonzero quasinilpotent contraction, $\operatorname{Lat} (T) = \{0,H\}, U$ is unitary of exact order $m$, and $UT = \omega TU$. For the dimension sequence $(d_n)_{n\geq 0}$ of the chosen witnessed tower in Section 3.4, with $d_n\to\infty$, for every $n\geq 1$ we have

\begin{equation}\label{eq:main-decay}
\Vert T^{d_{n}}\Vert  \le  2^{-(n+2)d_{n}}.
\end{equation}

\noindent\textup{(ii)}\enspace $H$ is the orthogonal direct sum of $H_{0},\ldots ,H_{m-1}$. All these sectors are infinite-dimensional, $T$ maps $H_{j}$ into $H_{j+1 \bmod  m}$, and $S_{j} = T^{m}|H_{j}$ has trivial closed invariant-subspace lattice on $H_{j}$.

\noindent\textup{(iii)}\enspace $A_{T}$ is a nonzero commutative radical Banach algebra acting transitively on $H$. Every nonzero $a \in  A_{T}$ is a quasiaffinity. $A_{T}$ has no zero divisors, no nonzero idempotent and no identity, and $J(B_{T}) = A_{T}$.

\noindent\textup{(iv)}\enspace $F$ is a proper nonzero closed subalgebra of $A_{T}$, with $F = A_{T^{m}}$. For each $j$ the restriction $\rho _{j}:F\to B(H_{j})$ is an injective contractive algebra homomorphism with transitive image.

\Needspace{12\baselineskip}
\noindent\textup{(v)}\enspace Each $A_{j}$ is a nonzero closed complex linear subspace. The finite direct sum $A_{T} = \oplus _{j=0}^{m-1} A_{j}$ is an algebra grading, with $A_{i} A_{j} \subset  A_{i+j \bmod  m}$, and

\[
A_{j} = \overline{\operatorname{span}\{T^{n} : n \ge  1, n \equiv  j \bmod  m\}}.
\]

The projections onto the homogeneous components are restrictions of the continuous linear maps on $B(H)$ given by

\begin{equation}\label{eq:fourier-projections}
P_{j}(a) = (1/m) \sum _{k=0}^{m-1} \omega ^{-jk} U^{k} a U^{-k}.
\end{equation}

For $0 \le  j < m, P_{j}$ has norm one on $B(H)$ and on $A_{T}$. For $a \in  A_{T}$ its decomposition $a = \sum _{j} P_{j}(a)$ is unique, and

\[
\max _{j} \Vert P_{j}(a)\Vert  \le  \Vert a\Vert  \le  \sum _{j} \Vert P_{j}(a)\Vert .
\]

The existential quantifier in this theorem is over the witnesses for each $m$ separately. No assertion is made that one operator admits all finite cyclic grading orders. The dimensions in $(i)$ are those of the chosen construction; the bound is not stated for every integer power. The norm-closed algebra decomposition in $(v)$ is not a Hilbert-space orthogonal decomposition. Faithfulness in $(iv)$ is injectivity and not bounded invertibility or isometry of the restriction map onto its image.

Proof organisation. Section 3 establishes the graded existence input from the pinned formal construction, including its quantitative estimate. Section 4 proves $(ii)$ and further consequences; Section 5 proves (iii)--(v). The exact Lean existential anchor is \nolinkurl{IPSR2C2.exists_combined_every_order}, in conjunction with the separate sector-transitivity and norm-one declarations. The intrinsic radical statement and the absence of any internal identity follow by the short deductions in Section 5. The additional V8 corollaries on the square, invariant-family injection, fixed-algebra non-ideality and collective norm are stated separately in Sections 4--5. This readable theorem statement is not a verbatim Lean declaration.

\section{A grading-compatible finite-block construction}

\subsection{The finite-stage input and its provenance}

We retain the finite-block construction and the Reach/Split mechanism of \cite{ref1}. This section gives the finite-block and limit arguments in sufficient detail to identify why the grading preserves the exclusion of invariant subspaces. The original multiplier, Reach, Split and limit arguments are due to \cite[§§2--5]{ref1}; the modifications are the congruence padding, homogeneous cyclic chain, compatible grading and terminal-power witness. The pinned upstream formal development and \nolinkurl{IPSG1C.lemma2_graded_witnessed} provide the precise imported results. The proof below is an exposition and adaptation of these arguments, not an independent reconstruction or claim of priority for the original counterexample. We use the inner product convention linear in its second variable, as in Lean; the original paper is linear in its first variable, so its displayed $\langle Av,w\rangle$ corresponds to our $\langle w,Av\rangle$.

Let $K$ be a finite-dimensional complex Hilbert space of dimension $q$, let $t$ be a cyclic nilpotent block $(t^{q}=0$ and a cyclic vector $e$ generates $K)$, and let $\tau >0$ with $\Vert t\Vert +\tau \le 1$. Assume $q\equiv 1 \bmod  m$ and that $K$ carries a unitary $Z$ with $Z^{m}=I, Zt=\omega tZ$ and $Ze=e$. The initial one-dimensional level $t=0, Z=I$ and $e\ne 0$ satisfies these conditions. Our task is to build a larger compatible cyclic nilpotent block, including the estimates needed by the upstream recursion.

For a block $t$, write $I(t)=t^{2}\mathbb{C}[t]$ and $I_{1}(t)=\{A\in I(t):\Vert A\Vert \le 1\}$; these correspond to \nolinkurl{IspMinimal.Alg2} and \nolinkurl{IspMinimal.I1}, not the unit ball of the full generated algebra. If $p(X)=\sum _{i} c_{i} X^{i}$, write $\operatorname{ell} (p)=\sum _{i} i|c_{i}|$ and $\operatorname{l1} (p)=\sum _{i} |c_{i}|$. For every $A\in I_{1}(t)$ choose $p$ with $A=t^{2}p(t)$ and $\operatorname{l1} (p)+\operatorname{ell} (p)\le L(t)$, where $L(t)\ge 1$. Throughout the construction $L(t)$ denotes exactly the chosen constant \nolinkurl{IspMinimal.Lconst}$(t)$ in the pinned Lean development, whose specification is \nolinkurl{IspMinimal.Lconst_spec}; it is not necessarily the least possible bound. Existence follows from finite-dimensionality of $I(t)$ and boundedness of coefficient functionals in a fixed basis. For contractions $B,C$ the telescoping identity for $B^{i}-C^{i}$ gives $\Vert p(B)-p(C)\Vert \le \operatorname{ell} (p)\Vert B-C\Vert$. Also $\Vert p(B)\Vert \le \operatorname{l1} (p)$. These are the coefficient estimates used throughout the construction.

The multiplier lemma of the original construction gives endpoints $-1$ and $+1$, small interior coefficients and cancellation of the product polynomial up to degree $q-1$. In its graded version (\nolinkurl{IspMinimal.exists_multipliers_graded}), for any positive interior allowance $r$, there are an integer $d\ge 2q$ with $d$ divisible by $m$, and coefficients $u_{0},\ldots ,u_{d}$ such that

\[
\begin{gathered}
u_{0} = -1, u_{d} = 1,\\
|u_{l}| \le  r (0<l<d),\\
X^{q} \mid  (\prod _{l=0}^{d} (1-u_{l} X))-1.
\end{gathered}
\]

For clarity, the original paper uses $d$ for the dimension of the preceding block and $D$ for the new number of slots; here $q$ is that dimension and $d=D-1$, matching the Lean implementation. For the multiplier argument let $N=\lfloor (q-1)/2\rfloor$ and $r_{0}=\min (r,1)$. For a positive integer $\nu$, truncate the power series $(1-X^{2})^{-1/\nu }$ to $g(X)=\sum _{k=0}^{N} a_{k} X^{2k}$, where $a_{0}=1$ and $a_{k}=(1/\nu )(1/\nu +1)\cdots (1/\nu +k-1)/k!$ for $k\ge 1$. Each $a_{k}$ is at most $1/\nu$, since $(1/\nu +j)/(j+1)\le 1$ for $j\ge 1$. The formal power series identity gives $(1-X^{2})g^{\nu }\equiv 1 \bmod  X^{q}$. Choose $\nu >N r_{0}^{-2N}$. If $\lambda$ is the reciprocal of a root of $g$ with $|\lambda |>r_{0}$, then $\sum _{k=1}^{N} |a_{k} \lambda ^{-2k}|\le N r_{0}^{-2N}/\nu <1$, contradicting $g(1/\lambda )=0$. For $N=0$ the polynomial is 1 and has no roots, so the root condition is vacuous. Factor $g$ into factors $1-\lambda X$, with multiplicities, repeat them $\nu$ times, and add zero multipliers to ensure $d\ge 2q$. The endpoints $-1$ and $+1$ contribute $1-X^{2}$. This is the original multiplier proof \cite[Lemma 3.1]{ref1}; the formal graded version uses $\nu$ and a truncation in $X^{2}$ with the same divisibility conclusion. To obtain $d\equiv 0 \bmod  m$, insert additional zero interior coefficients before the final endpoint in the original list. Each inserted factor is 1, so the cancellation polynomial is unchanged; the endpoint and interior conditions are preserved, as is the lower bound on the number of slots. Put $D=d+1$ and $Q=qD$. Then $D\equiv Q\equiv 1 \bmod  m$. This padding is the first construction-specific modification; by itself it does not prove that all required analytic estimates remain valid. The graded finite-block lemma supplies the latter.

\subsection{The block grading}

For the actual step use the preceding multiplier lemma with $r=\tau$. On $K^{D}$, using slots indexed $0,\ldots ,D-1$, put

\[
\begin{gathered}
x = I_{D} \otimes  t,\\
y = \operatorname{diag} (u) \otimes  t + \tau  J \otimes  I_{K},\\
Z' = \operatorname{diag} (1,\omega ,\ldots ,\omega ^{D-1}) \otimes  Z,
\end{gathered}
\]

where $J$ sends each slot to its successor and annihilates the last slot. The covariance of $x$ and $y$ follows from $Zt=\omega tZ$ and from the slot shift increasing the phase by one. In particular $Z'x=\omega xZ'$ and $Z'y=\omega yZ'$. The operator $Z'$ is unitary and $(Z')^{m}=I$.

The operators $x$ and $y$ commute, and $x^{q}=0$. Let $F_{l}$ consist of vectors whose slots below $l$ vanish. Each $y-u_{l} x$ maps $F_{l}$ to $F_{l+1}$; consequently $\prod _{l}(y-u_{l} x)=0$. Commutativity permits expansion as a sum of terms $x^{k} y^{D-k}$ with coefficients from $\prod _{l}(1-u_{l} X)$. The cancellation modulo $X^{q}$ and $x^{q}=0$ imply that the product equals $y^{D}$. Hence $y^{D}=0$.

Define $g_{i,j}=x^i y^j[e]_0$ and put
\[
G=\operatorname{span}\{g_{i,j}:0\le i<q,\ 0\le j<D\}.
\]
Because $x$ and $y$ commute and $x^q=y^D=0$, the span $G$ is invariant under both $x$ and $y$. Since $e$ is cyclic for $t$, each $b\in K$ is a linear combination of $e,te,\ldots,t^{q-1}e$. Applying $x^i$ to $[e]_0$ gives $[t^i e]_0$, so $[b]_0\in G$ for every $b\in K$. Suppose inductively that $[b]_l\in G$ for every $b\in K$. For $l<D-1$, invariance gives
\[
[b]_{l+1}=\tau^{-1}(y-u_l x)[b]_l\in G.
\]
Thus every slot lies in $G$, and $G=K^D$. The displayed family consists of exactly $qD$ vectors spanning the $qD$-dimensional space, hence is a basis. It need not be orthogonal.  The relevant upstream lemmas are \nolinkurl{yOp_pow_eq_zero} and \nolinkurl{span_lift_yOp} in \nolinkurl{Minimal/Lemma2Setup.lean}. Here $[e]_{0}$ has $e$ in the first slot and zeros elsewhere. Because $Z'[e]_{0}=[e]_{0}$, each $g_{i,j}$ has weight $\omega ^{i+j}$. The correction $R$ annihilates $g_{i,j}$ when $i<q-1$, sends $g_{q-1,j}$ to $g_{0,j+1}$ for $j<D-1$, and annihilates the final basis vector $g_{q-1,D-1}$. On the nonzero transitions of $R$ the ratio of the output weight to the input weight is $\omega ^{2-q}=\omega$, since $q\equiv 1 \bmod  m$. Therefore $Z'R=\omega RZ'$. The corrected operator $S=x+\varepsilon R$, for the small positive scalar $\varepsilon$ chosen by the witnessed construction, has the same covariance. More precisely $S^{i+qj}[e]_{0}=\varepsilon ^{j} g_{i,j}$; this proves cyclicity, the nilpotency index $qD$ and the block annihilator condition. On each $g_{i,j}, q$ successive applications of $S$ return the first index to $i$ and advance $j$ by one, with precisely one factor $\varepsilon$, unless the terminal vector is reached, in which case the result is zero. Since $y g_{i,j}=g_{i,j+1}$ for $j<D-1$ and is zero on the last column, this proves $S^{q}=\varepsilon y$ on a basis. The correction also satisfies $R y^{D-1}=0$, because the range of this power is spanned by the last column of the cyclic basis, on which $R$ vanishes. The vector $[e]_{0}$ is cyclic for $S$ and belongs to grade zero.

The isometric endpoint embedding

\[
E(v) = ([v]_{0} + [v]_{D-1})/\sqrt{2}
\]

intertwines $Z$ and $Z'$: the phases at both endpoints are 1, since $D-1$ is divisible by $m$. Hence $Z'E=EZ$. The new dimension is $Q=qD$, so the congruence needed for the next step persists. The formal finite-block grading argument is in \nolinkurl{IPSG1B1} and \nolinkurl{IPSG1B2}; the graded witnessed lemma in \nolinkurl{IPSG1C} combines it with the estimates required by the recursion.

\subsection{The graded witnessed finite-block lemma and preservation of Reach/Split}

Under the hypotheses of 3.1, the lemma \nolinkurl{IPSG1C.lemma2_graded_witnessed} supplies $d$ divisible by $m$ with $d\ge 2q$ and $d\ge 2, S$ on $K^{d+1}$, and a positive Reach witness $\mu$. In addition to the congruence, covariance, fixed cyclic vector and embedding compatibility above, it gives the following conclusions, in the notation of the upstream construction:

\[
\begin{gathered}
\operatorname{IsBlock} (S,qD),\\
\Vert S - \operatorname{lift} (t)\Vert  \le  \tau ,  \Vert S\Vert  \le  1,\\
\Vert S^{qD-1}\Vert  \le  (\Vert t^{q-1}\Vert  \tau )^{D-1} \Vert t^{q-1}\Vert .
\end{gathered}
\]

Define $\operatorname{Vminus} (v)=\sqrt{2} v_{0}$ and $\operatorname{Vplus} (v)=\sqrt{2} v_{D-1}$, and $\operatorname{sepOp} (Ap,Am)=Am\oplus 0\oplus \cdots \oplus 0\oplus Ap$, with the plus operator in the last slot. The map $\operatorname{lift} (t)$ applies $t$ in every slot. The endpoint maps are left inverses of the embedding $E$, and $(\Vert \operatorname{Vminus} (v)\Vert ^{2}+\Vert \operatorname{Vplus} (v)\Vert ^{2})/2\le \Vert v\Vert ^{2}$. These are the exact definitions and elementary estimates of \nolinkurl{Minimal/Slots.lean}.

For $v,w$ with norms at most 2 and $\Vert \operatorname{Vminus} (v)\Vert ,\Vert \operatorname{Vplus} (w)\Vert$ at least $1/2$, Reach provides an $A$ in $I_1(S)$ with $\operatorname{Re} \langle w,Av\rangle \ge \mu$. For $Ap,Am$ in $I_1(t)$, Split provides a $G$ in $I_1(S)$ with $\Vert G-\operatorname{sepOp} (Ap,Am)\Vert \le 24 L(t)\tau$. Here $I_1, \operatorname{Vminus} , \operatorname{Vplus} , \operatorname{sepOp}$, lift and Lconst are exactly the definitions of the pinned upstream development, not arbitrary unit balls, embeddings or constants. The hypotheses also include $\omega ^{m}=1, |\omega |=1, \omega ^{q-1}=1$, pointwise norm preservation of $Z$ and its finite order. These are ensured at each level by the recursive invariants. Primitivity is used later to distinguish the sectors.

Here are the reasons the same $S$ satisfies all three analytic requirements. They identify explicitly the interface between the new grading and the original proof.

Perturbation and terminal-power witness. Choose $\varepsilon =\tau /(\Vert R\Vert +1)>0$. Then $\Vert S-x\Vert =\Vert \varepsilon R\Vert \le \tau$ and $\Vert S\Vert \le 1$. Recall that $d=D-1$. The range of $y^d$ lies in the final column, namely the span of the vectors $g_{i,D-1}$ for $0\le i<q$. On that column $R$ vanishes, and $x$ preserves the column: it advances $i$ by one or annihilates the vector at $i=q-1$. Consequently $S=x+\varepsilon R$ acts as $x$ on the entire column, and every iterate remains there. This gives $Sy^d=xy^d$ and, by iteration, $S^{q-1}y^d=x^{q-1}y^d$. Moreover $x^{q-1}$ kills the diagonal term of $y$, by $t^{q}=0$. It commutes with the slot shift $J$, hence $x^{q-1}y^{d}=\tau ^{d} x^{q-1}J^{d}$. Using $S^{q}=\varepsilon y$ yields

\[
\begin{gathered}
S^{qD-1}=\varepsilon ^{d} S^{q-1}y^{d}=(\varepsilon \tau )^{d} x^{q-1}J^{d},\\
\Vert S^{qD-1}\Vert \le (|\varepsilon |\tau )^{d} \Vert t^{q-1}\Vert .
\end{gathered}
\]

The coupling estimate does not require an assumption on $\Vert R\Vert$ unrelated to the block. Indeed take $v=x^{q-1}[e]_{0}$. Its norm is $\Vert t^{q-1}e\Vert$. The slot 1 coordinate of $\varepsilon Rv$ is $\varepsilon \tau e$, so $|\varepsilon |\tau \Vert e\Vert \le \Vert \varepsilon R\Vert \Vert t^{q-1}e\Vert \le \tau \Vert t^{q-1}\Vert  \Vert e\Vert$. Cancelling positive $\tau \Vert e\Vert$ gives $|\varepsilon |\le \Vert t^{q-1}\Vert$. This proves the stated terminal bound. The precise anchors are \nolinkurl{IPSG1B2.exists_S_graded} (including the coupling estimate), \nolinkurl{IPSQ3B.terminal_layer_transfer} and \nolinkurl{IPSQ3A.enlarged_terminal_norm_bound}. The formal proof uses the norm inequality; no claim of exact terminal norm equality is necessary.

Reach (adapted exposition of \cite[Lemma 3.2(b)]{ref1}). Put $k=q^{2}$ and $Q=qD$. Since $d\ge 2q$, we have $Q\ge 2k+1$. As $S^{k}=\varepsilon ^{q} y^{q}$, every vector in $\operatorname{ran}  S^{k}$ has zero first slot, while the last slot is contained in $\ker  S^{k} (y$ acts there as $t)$. A vector $v$ with nonzero first slot lies outside $\operatorname{ran}  S^{k}$. For a cyclic nilpotent block, a nonzero $v$ with first nonzero cyclic-chain coefficient at index $l$ generates $\operatorname{ran}  S^{l}$ under $\mathbb{C}[S]$, and $\operatorname{ran}  S^{Q-k}=\ker  S^{k}$. Since $l<k$ and $Q\ge 2k+1, S^{2}\mathbb{C}[S]v=\operatorname{ran}  S^{l+2}$ contains $\ker  S^{k}$. Thus for $w$ with nonzero last slot we can find $A_{0}\in I(S)$ sending $v$ to $[w_{D-1}]_{D-1}$. Then $\operatorname{Re} \langle w,A_{0}v\rangle =\Vert w_{D-1}\Vert ^{2}>0$. Normalise $A_{0}$ by its nonzero norm. The supremum of $\operatorname{Re} \langle w,Av\rangle$ over $A\in I_{1}(S)$ is attained, since $I_{1}(S)$ is compact in finite dimension; it is continuous in $v,w$ by the norm-one bound and positive on the compact set defined by the Reach hypotheses. Its positive minimum supplies $\mu$ (if the set is empty any positive $\mu$ suffices). Equivalently, each pair of vectors admits a positive witness margin on an open neighbourhood by continuity; a finite subcover of the compact set of pairs yields a uniform positive lower bound after taking the minimum of the finitely many margins. The formal proof invokes \nolinkurl{IspMinimal.qual_reach} and \nolinkurl{IspMinimal.reach_of_qual} directly with the very same $S$, not a newly chosen ungraded block. In particular, the Reach polynomial need not itself be homogeneous.

Split (adapted exposition of \cite[Lemma 3.2(c)]{ref1}). Let $E_{-},E_{+}$ be the projections onto the first and last slots and put $\sigma =E_{+}-E_{-}$ and $B=x\sigma$. The letter $B$ here denotes the auxiliary endpoint operator, not the grading $Z$ or the unital algebra $B_{T}$. We have $B^{2}\pm xB=2x^{2}E_{\pm }, \Vert B\Vert \le 1, \Vert y\Vert \le 2$ and $\Vert y-B\Vert \le 2\tau$, because the interior multipliers have modulus at most $\tau$ and the shift coefficient is $\tau$. Indeed $y^{2}-B^{2}=y(y-B)+(y-B)B$ and $Sy-xB=S(y-B)+(S-x)B$. Using $\Vert S\Vert \le 1$ and $\Vert S-x\Vert \le \tau$ gives $\Vert y^{2}-B^{2}\Vert \le 6\tau$ and $\Vert Sy-xB\Vert \le 3\tau$. These are the two estimates in the upstream \nolinkurl{norm_W_sub_aux} lemma; in particular the second uses the contraction $S$, not the potentially larger norm of $y$. Put $W_{\pm }=(y^{2}\pm Sy)/2$. The identity $S^{q}=\varepsilon y$ with $\varepsilon \ne 0$ ensures $W_{\pm }\in S^{2}\mathbb{C}[S]$, and $\Vert W_{\pm }-x^{2}E_{\pm }\Vert \le 9\tau /2$. For $Ap,Am\in I_{1}(t)$ choose polynomials $p_{\pm }$ with $A_{\pm }=t^{2}p_{\pm }(t)$ and weighted coefficient bound $L(t)$. The operator $G_{0}=\sum _{\pm } p_{\pm }(S)W_{\pm }$ belongs to $I(S)$. The target $C=\operatorname{sepOp} (Ap,Am)=\sum _{\pm } p_{\pm }(x)x^{2}E_{\pm }$ has norm at most 1. For each sign, expand the difference as $p_{\pm }(S)(W_{\pm }-x^{2}E_{\pm })+(p_{\pm }(S)-p_{\pm }(x))x^{2}E_{\pm }$. Since $\Vert x^{2}E_{\pm }\Vert \le 1$, the two terms have norms at most $(9\tau /2)\operatorname{l1} (p_{\pm })$ and $\tau  \operatorname{ell} (p_{\pm })$. With $\operatorname{l1} (p_{\pm })+\operatorname{ell} (p_{\pm })\le L(t)$, summing over the signs yields a bound of $9L(t)\tau$. Take $\beta=12L(t)\tau$, which majorises this error. The stated Split constant below is unchanged. Therefore $G=G_{0}/(1+\beta )$ belongs to $I_{1}(S)$ and $\Vert G-C\Vert \le \beta \Vert G\Vert +\beta \le 24L(t)\tau$. In Lean, this proof is imported as \nolinkurl{IspMinimal.split}, through \nolinkurl{norm_y_sub_Z_le}, \nolinkurl{norm_W_sub_le} and \nolinkurl{split_one_sign} in \nolinkurl{Minimal/Lemma2Split.lean}. The padded list of multipliers satisfies every endpoint and smallness hypothesis of that theorem, and the corrected $S$ retains both required norm estimates and the coupling identity. No grading requirement is imposed on $G$.

It follows that the full witnessed lemma is obtained without replacing the Reach/Split witnesses by grading projections or modifying the analytic constants. The proof of \nolinkurl{IPSG1C.lemma2_graded_witnessed} explicitly invokes \nolinkurl{qual_reach}, \nolinkurl{reach_of_qual} and split after obtaining $S$ from \nolinkurl{IPSG1B2.exists_S_graded}. All its conclusions concern that same $S$. The broader claim about all admissible ungraded parameter choices is outside this paper's certified scope.

\subsection{Compatible limit and quantitative quasinilpotency}

Let $K_{n},t_{n},Z_{n}$ denote the finite levels of the graded witnessed tower, $d_{n}=dim K_{n}$ and $D_{n}$ the number of slots in the step from $n$ to $n+1$. The recursive structure GLevel/GLink of \nolinkurl{IPSG2A} retains the original tower data and all graded witnesses. It begins with $d_{0}=1$ and has

\[
\begin{gathered}
d_{n+1}=d_{n} D_{n},  D_{n}\ge 2d_{n}+1,\\
d_{n}\equiv D_{n}\equiv 1 \bmod  m,  d_{n}\to \infty .
\end{gathered}
\]

The two congruences have different roles: $q=d_{n}\equiv 1 \bmod  m$ makes the cyclic boundary correction homogeneous, while $D_{n}\equiv 1 \bmod  m$ makes the endpoint embedding equivariant. The perturbation parameters also have distinct roles: $\varepsilon$ scales $R, \tau$ couples adjacent slots and bounds the local approximation, and the recursively chosen $\tau _{n+1}$ controls the next stage and the future Reach/Split margin.

We choose the perturbation allowance before choosing the next block. Start with $\tau _{0}=\mu _{0}=1$, let $\mu_{\min,n}=\min \{\mu _{0},\ldots ,\mu _{n}\}$, and choose

\[
\begin{gathered}
\tau _{n+1}=\min \{\tau _{n}/2, 2^{-n-3} \mu_{\min,n}/(24 L(t_{n}))\},\\
\gamma _{n+1}=24 L(t_{n})\tau _{n+1}.
\end{gathered}
\]

This is the actual schedule of \nolinkurl{IPSG2A.exists_next_graded}. Since $\mu_{\min,n}>0$ and $L(t_{n})\ge 1, \tau _{n+1}>0; \mu_{\min,n}\le 1, \gamma _{n+1}\le 2^{-n-3} \mu _{k}$ for all $k\le n$, and $\Vert t_{n}\Vert +\tau _{n+1}\le 1$ by induction from the perturbation bound and the geometric budget. Let $E_{n}$ be the step embedding, with endpoint maps $\operatorname{Vminus} _{n},\operatorname{Vplus} _{n}$. The estimate $\Vert t_{n+1}E_{n} v-E_{n} t_{n} v\Vert \le \tau _{n+1}\Vert v\Vert$ follows from $xE_{n}=E_{n} t_{n}$. For any polynomial $p, \Vert p(t_{n+1})\Vert \le \Vert p(t_{n})\Vert +\operatorname{ell} (p)\tau _{n+1}$, by the contraction estimate and $\Vert \operatorname{lift} (p(t_{n}))\Vert \le \Vert p(t_{n})\Vert$. The endpoint identities and the averaged squared-norm bound from 3.3 hold, as do Reach and Split with the recorded $\mu$ and $\gamma$; the dimensions strictly increase. In bilinear form the Split error is bounded by $\gamma _{n+1}\Vert v\Vert \Vert w\Vert$, using the identity $\operatorname{sepOp}=(\operatorname{Vplus}^{*}Ap\operatorname{Vplus}+\operatorname{Vminus}^{*}Am\operatorname{Vminus})/2$. These are precisely the fields of \nolinkurl{IspMinimal.Tower} in \nolinkurl{Minimal/Tower.lean}. In particular, the original exclusion theorem requires more than a chain of nilpotent approximations.

The formal object \nolinkurl{IPSG2A.wTower} $c$ supplies these fields by forgetting the extra grading and terminal-power data of GLevel/GLink. The embedding at each step intertwines $Z_{n}$ and $Z_{n+1}$. The upstream \nolinkurl{IspMinimal.exists_embed} supplies compatible isometries $J_{n}:K_{n}\to H$, with $J_{n+1}E_{n}=J_{n}$ and a dense union of ranges. Write $P_{n}=J_{n} J_{n}^{*}$ for the orthogonal projections (distinct from the algebra projections in Theorem $2.1)$. The pinned formal proof constructs $T$ as the strong limit of $J_{n} t_{n} J_{n}^{*}$, not as the norm limit of these zero-extended compressions; the latter is not asserted. On a vector in an embedded finite level the step intertwining estimates bound the successive differences by the summable $\tau$ schedule. Uniform contractivity and density give strong convergence on $H$. In the pinned formal development (\nolinkurl{Tower.exists_limit_op} and \nolinkurl{Tower.isLimit_of_inter} in \nolinkurl{Minimal/Limit.lean}) the limit approximation includes

\[
\Vert T J_{n} v - J_{n} t_{n} v\Vert  \le  2\tau _{n+1}\Vert v\Vert .
\]

The grading on the dense union is well defined by $U J_{n} v = J_{n} Z_{n} v$. It extends continuously as a norm-preserving linear map to $H$, satisfies $U^{m}=I$ by density, and is therefore unitary. To pass covariance to the limit, fix $J_{n} v$ and represent it in any later level $K_{l}$ by the isometric embedding. Using the covariance at level $l$ and the approximation estimate twice gives

\[
\Vert UT J_{n} v - \omega TU J_{n} v\Vert  \le  4\tau _{l+1}\Vert v\Vert .
\]

As $\tau _{l}$ tends to zero, covariance follows on the dense union, and continuity gives $UT=\omega TU$ on $H$. This argument does not assume that $t_{n}$ is the restriction of $T$ to $K_{n}$ or that the embedded finite-dimensional levels are $T$-invariant. The exact limit construction and covariance are in \nolinkurl{IPSG2B.exists_graded_limit} and \nolinkurl{grade_extension_symmetry}. The same IsLimit record gives, for every polynomial $p$ and $v\in K_{n}$,

\[
\begin{gathered}
\Vert p(T)J_{n} v-J_{n} p(t_{n})v\Vert \le 2\operatorname{ell} (p)\tau _{n+1}\Vert v\Vert ,\\
\Vert p(T)\Vert \le \Vert p(t_{n})\Vert +2\operatorname{ell} (p)\tau _{n+1}.
\end{gathered}
\]

The following explains the invariant-subspace exclusion argument imported from \cite[§5]{ref1}, in its precise formal version. This is not a new proof of the original exclusion mechanism.

Suppose $M$ is a proper nonzero closed $T$-invariant subspace. Choose unit vectors $\xi \in M$ and $\zeta \in M^{\perp }$; then $\langle \zeta ,p(T)\xi \rangle =0$ for every polynomial $p$. Choose $b$ so that both $\Vert \xi -P_{b} \xi \Vert$ and $\Vert \zeta -P_{b} \zeta \Vert$ are at most $1/8$, using strong convergence of $P_{n}$ to $I$. Fix $N=b+1+k$ for $k\ge 0$ and set $v=J_{N}^{*}\xi , w=J_{N}^{*}\zeta$. The endpoint maps along the tower give $2^{k}$ maps $V^{s}:K_{N}\to K_{b+1}$, indexed by sequences $s$ of $k$ endpoint choices. Their compositions recover vectors embedded from $K_{b+1}$, and their mean squared norm on any $u$ is at most $\Vert u\Vert ^{2}$, by repeated application of the endpoint squared-norm inequality. Let $a=E_{b} J_{b}^{*}\xi$ and $a'=E_{b} J_{b}^{*}\zeta$. Both have norms in $[7/8,1]$. The mean squared distances of $V^{s} v$ from $a$ and of $V^{s} w$ from $a'$ are each at most $1/64$, because $v$ and $w$ are within $1/8$ of the respective embedded vectors.

Fibres. For a choice $s$ with both distances strictly less than $1/4$, the appropriate first and last endpoint coordinates (after scaling by $\sqrt{2})$ have norm at least $7/8-\sqrt{2}/4>1/2$ and the fibre norms are at most $5/4$. Reach at step $b$ gives $A_{s}\in I_{1}(t_{b+1})$ with real inner product at least $\mu _{b+1}$. Set $A_{s}=0$ on other choices. The fraction of bad choices is at most $1/2$, by the mean squared estimates and the union bound. Hence $C=2^{-k}\sum _{s}(V^{s})^{*} A_{s} V^{s}$ satisfies $\operatorname{Re} \langle w,Cv\rangle \ge \mu _{b+1}/2$. This is \nolinkurl{IspMinimal.Tower.fibers}.

Iterated splitting. Index the choices by increasing level, so that for $s=(s_{b+1},\ldots,s_{N-1})$, with each $s_l$ equal to minus or plus, the composition $V^s=V_{b+1}^{s_{b+1}}\cdots V_{N-1}^{s_{N-1}}$ acts from $K_N$ to $K_{b+1}$ (the rightmost map acts first). Group the family $A_s$ by its last choice, at level $N-1$, and recursively group each resulting subfamily by its last remaining choice. The target for any such subfamily at level $l$ is the average of the pullbacks of its fibre operators to $K_l$, with weight $2^{-(l-b-1)}$. At the base $l=b+1$ the composition is empty and the target is just the selected fibre operator $A_s\in I_1(t_{b+1})$; take that operator as the approximant, with zero error.

At each higher level $l$, the target is the separated operator of the two targets at level $l-1$, by the identity
\[
\operatorname{sepOp}(C_+,C_-)=\tfrac12\big((V_{l-1}^{-})^* C_- V_{l-1}^{-}+(V_{l-1}^{+})^* C_+ V_{l-1}^{+}\big).
\]
Here minus denotes the first slot and plus the last slot. The difference of two such separated operators is block-diagonal, with the corresponding differences on the two orthogonal endpoint slots and zero on the intermediate slots. Its norm is the maximum of the two endpoint error norms. Use the two inductively constructed approximants in $I_1(t_{l-1})$ as inputs to Split at step $l-1$. It produces an approximant in $I_1(t_l)$, with error at most $\gamma_l$ relative to their separated operator. The triangle inequality bounds the error relative to the target by the maximum of the two inherited errors plus $\gamma_l$. In particular, the approximants retain their norm-at-most-one bound at every step; errors are not multiplied by the number of fibres. Induction from the zero-error base case gives at level $N$ an operator $A_N\in I_1(t_N)$ such that
\[
\Vert A_N-C\Vert\le\rho_N,\qquad \rho_N=\sum_{b+1<l\le N}\gamma_l.
\]
This is the recursive error propagation of \nolinkurl{IspMinimal.Tower.splitting}. Since $\Vert v\Vert,\Vert w\Vert\le1$, it costs at most $\rho_N$ to replace $C$ by $A_N$ in the real inner product entering the limit contradiction below. Each $A_{N}$ is a finite polynomial in $t_{N}$ divisible by $t_{N}^{2}$: choose $r_{N}(X)=X^{2}p_{N}(X)$ so that $A_{N}=r_{N}(t_{N})$ and $\operatorname{l1} (p_{N})+\operatorname{ell} (p_{N})\le L(t_{N})$. Consequently $\operatorname{ell} (r_{N})\le 2L(t_{N})$.

Limit. The IsLimit estimates give $\Vert r_{N}(T)\Vert \le 1+\gamma _{N+1}\le 2$ and $\Vert r_{N}(T)J_{N}v-J_{N} A_{N}v\Vert \le \gamma _{N+1}\Vert v\Vert$, since $2\operatorname{ell} (r_{N})\tau _{N+1}\le 4L(t_{N})\tau _{N+1}\le \gamma _{N+1}$. Set $\Delta _{N}=\Vert \xi -P_{N}\xi \Vert +\Vert \zeta -P_{N}\zeta \Vert$. Inserting $P_{N}\xi$ and $P_{N}\zeta$ in the inner product costs at most $2\Delta _{N}$. Replacing the finite-level operator by $C$ costs at most $\rho _{N}+\gamma _{N+1}$ in total, so

\[
0=\operatorname{Re} \langle \zeta ,r_{N}(T)\xi \rangle  \ge  \mu _{b+1}/2-\rho _{N}-\gamma _{N+1}-2\Delta _{N}.
\]

The perturbation schedule ensures $\rho _{N}+\gamma _{N+1}\le \mu _{b+1}/4$, by summing the geometric majorants for the steps after $b+1$. Thus $\mu _{b+1}/4\le 2\Delta _{N}$ for every $N\ge b+1$, whereas $\Delta _{N}$ tends to zero. This contradicts $\mu _{b+1}>0$. The exact formal anchors are \nolinkurl{Tower.limit_step} and \nolinkurl{Tower.no_invariant_subspace}, using the IsEmbed and IsLimit witnesses of our graded tower. The embedded finite-dimensional levels need not be $T$-invariant. The convergence of the zero-extended finite-rank operators is strong operator convergence; operator-norm convergence is not asserted or used. This proves the required exclusion for our chosen $T$, with precisely the upstream analytic assumptions and unchanged proof. The limiting operator is nonzero: on an infinite-dimensional Hilbert space the zero operator preserves every closed linear subspace, so it cannot be transitive.

For completeness, the quantitative quasinilpotency argument can be given without fractional exponents in the recursion. Set $h_{n}=\Vert t_{n}^{d_{n}-1}\Vert$. The retained finite-block witness gives

\[
h_{n+1} \le  (h_{n} \tau _{n+1})^{D_{n}-1} h_{n}.
\]

The stronger budget above implies $24 L(t_n) \tau _{n+1}\le 2^{-n-3}$ because $\mu_{\min,n}\le 1$, and $\tau _{n+1}\le \tau _{n}/2$. The coefficient estimate (\nolinkurl{IPSQ2.Lconst_power_lower}) yields $L(t_n) h_{n}\ge d_{n}-2$ for $n\ge 1$. To see this directly, let $t$ be a cyclic nilpotent block of dimension $d\ge3$ and set $h=\Vert t^{d-1}\Vert>0$. Then $A=t^{d-1}/h$ belongs to $I_1(t)$. The defining coefficient bound gives a polynomial $p$ with $A=t^2p(t)$ and $\operatorname{l1}(p)+\operatorname{ell}(p)\le L(t)$. The operators $I,t,\ldots,t^{d-1}$ are linearly independent, as is seen by applying a linear relation to a cyclic vector. Comparing coefficients modulo $X^d$ in $X^2p(X)$ and $X^{d-1}/h$ therefore forces the coefficient of $X^{d-3}$ in $p$ to equal $1/h$. It follows that
\[
L(t)\ge\operatorname{l1}(p)+\operatorname{ell}(p)\ge\frac{1+(d-3)}{h},\qquad L(t)h\ge d-2.
\]
This is the coefficient lower bound used in the induction below. Since $d_{n}\ge 3$ for $n\ge 1, h_{n}>0$ and $\tau _{n+1}>0$, the budget implies

\[
24(d_{n}-2) \tau _{n+1} \le  2^{-n-3}h_{n}.
\]

As $2d_{n}\le 24(d_{n}-2)$, it follows in particular that

\[
2d_{n} \tau _{n+1}\le h_{n},  \tau _{n+1}\le h_{n}.
\]

Thus $h_{n+1}\le h_{n}^{2D_{n}-1}$. For the initial level $h_{0}=1$ and $24 L(t_{0})\tau _{1}\le 1/8$, so $\tau _{1}\le 1/192\le 2^{-5}$. Therefore $h_{1}\le 2^{-5(D_{0}-1)}\le 2^{-3d_{1}}$, using $D_{0}\ge 3$ and $d_{1}=D_{0}$. For $n\ge 1$, the elementary inequality

\[
(n+3)d_{n} D_{n} \le  (n+2)d_{n}(2D_{n}-1)
\]

follows from $(n+1)D_{n}\ge n+2$. Induction now gives $h_{n}\le 2^{-(n+2)d_{n}}$. The polynomial approximation clause of the limit theorem, applied to $X^{d_{n}}$ and using $t_{n}^{d_{n}}=0$, gives $\Vert T^{d_{n}}\Vert \le 2d_{n} \tau _{n+1}$. Combining these inequalities proves

\[
\Vert T^{d_{n}}\Vert  \le  2^{-(n+2)d_{n}}.
\]

Since $d_{n}$ tends to infinity, the spectral-radius formula gives $r(T)=0$. This is the witnessed graded argument of \nolinkurl{IPSG2C} (\nolinkurl{budget_controls_terminal}, \nolinkurl{terminal_geometric_bound}, \nolinkurl{limit_geometric_bound} and \nolinkurl{witness_spectral_radius_zero}). It establishes a sufficient rate along the selected dimensions. Neither it nor the paper asserts a uniform comparison with the dimension schedules of other constructions.

\subsection{Infinite sectors and exact order}

At each level the nilpotent block has the independent cyclic chain $e_{n},t_{n} e_{n},\ldots ,t_{n}^{d_{n}-1}e_{n}$. Its weight at position $l$ is $\omega ^{l}$. For fixed $j$, the positions $j,j+m,j+2m$,... below $d_{n}$ give independent vectors of weight $\omega ^{j}$, and their number tends to infinity with $d_{n}$. Compatible embeddings into $H$ preserve independence and weight. Hence all $H_{j}$ are infinite-dimensional. Distinct weights are orthogonal, since $U$ is unitary and $\omega$ is primitive. The finite Fourier operators $Q_{j}=(1/m)\sum _{k=0}^{m-1}\omega ^{-jk}U^{k}$ decompose every vector into these eigenspaces. In particular $U$ has exact order $m$, as a nonzero vector in $H_{1}$ has eigenvalue $\omega$. The exact anchor \nolinkurl{IPSG3A2.exists_orthogonal_infinite_sectors} packages these conclusions together with contraction, spectral radius zero, quantitative decay, covariance and trivial $\operatorname{Lat} (T)$. Choosing a primitive complex root for each $m\ge 2$ discharges the additional primitive-phase hypothesis (\nolinkurl{IPSR2C2.exists_primitive_spec}). This completes the construction input to Theorem 2.1.

\section{Sectors, powers and invariant subspaces}

The following results use the properties of the witnesses in Section 3, but most of their proofs apply to any operator with the indicated covariance and transitivity. We supply the elementary arguments to distinguish general consequences from the construction itself.

\subsection{Transitivity on the sectors}

\par\medskip\noindent\claimlabel{Proposition 4.1}Let $T$ be transitive and $U$ a unitary of order $m$ satisfying $UT=\omega TU$ for primitive $\omega$. Then each nonzero $H_{j}$ is invariant under $T^{m}$, and $T^{m}|H_{j}$ is transitive on $H_{j}$.

\begin{proof}Covariance implies $UT^{r}=\omega ^{r} T^{r} U$, so $T^{r}$ sends $H_{j}$ into $H_{j+r \bmod  m}$, and $T^{m}$ preserves each $H_{j}$. Let $M\subset H_{j}$ be closed, nonzero and invariant under $T^{m}$. The closed linear span $L$ of $T^{r} M$ for $0\le r<m$ is nonzero and $T$-invariant: multiplication by $T$ moves each term to the next, and the last term into $M$. Therefore $L=H$. Applying the bounded orthogonal projection $Q_{j}$ to the defining linear span gives a subset of $M$, since $r=0$ is the only grade-preserving term. By continuity and closedness, $Q_{j}(L)\subset M$; hence $H_{j}\subset M$. Thus $M=H_{j}$.\end{proof}

This is the conclusion of \nolinkurl{IPSG3B1.sector_transitive}. All $H_{j}$ are reducing for $T^{m}$, because their orthogonal complements are the sums of the other invariant sectors. This proves Theorem 2.1(ii).

\subsection{Halmos and Pearcy's square questions}

\par\medskip\noindent\claimlabel{Corollary 4.2}There exists a quasinilpotent contraction $T$ on a separable infinite-dimensional complex Hilbert space with $\operatorname{Lat} (T)=\{0,H\}$, for which $T^{2}$ has a closed reducing subspace of infinite dimension and infinite codimension.

\begin{proof}Take $m=2$. Then $U^{2}=I, U$ is unitary, $UT=-TU$, and $UT^{2}=T^{2}U$. The orthogonal projections $(I\pm U)/2$ have infinite-dimensional ranges $H_{0},H_{1}$ and commute with $T^{2}$. Either range gives the asserted subspace. Neither is $T$-invariant by transitivity of $T$.\end{proof}

This simultaneously gives a negative instance of the ordinary square question of Halmos and the mixed question attributed to Pearcy. The stronger prescribed-order statement follows for each $m$ separately. The separate formal anchor \nolinkurl{IPSV8Square.exists_square_reducing_pair} states the order-two existence, orthogonal spanning by the two phase sectors, closedness, infinite-dimensionality, square invariance and internal transitivity in ambient-submodule form. Reducing and infinite codimension follow from the orthogonal decomposition; these are the readable deductions just proved. This is among the nine additional accepted V8 declarations. The consequence is not that every transitive operator has such powers. Nor is it a claim of first resolution of either historical question.

A distinction concerning the commutant is worth recording. For every $k\ge 1$, a hyperinvariant subspace of $T^{k}$ would be invariant under $T$, since $T$ commutes with $T^{k}$. Thus $T^{k}$ has no proper nonzero closed hyperinvariant subspace. In particular $T^{m}$ has a transitive commutant even though its invariant-subspace lattice is nontrivial. This statement does not assert that the commutant is commutative, and is a direct paper-level deduction rather than a separately audited declaration. The distinction is not specific to our construction: if $S$ is transitive, the two coordinate projections and the two coordinate-interchanging matrix units belong to the commutant of $S\oplus S$. A closed hyperinvariant subspace of $S\oplus S$ is therefore a direct sum of two identical closed $S$-invariant subspaces, hence zero or the whole space.

\subsection{Quasiaffine bridges and invariant graphs}

For any nonzero bounded operator $a$ commuting with a transitive $T$, its kernel and closure of its range are $T$-invariant. As $a\ne 0$ the kernel cannot be $H$ and the range closure cannot be zero. Hence $a$ is a quasiaffinity. Applying this to $T$ itself gives injectivity and dense range, and the same holds for all positive powers. In particular each $S_{j}$ is injective, and $r(S_{j})=0$ because $\Vert S_{j}^{k}\Vert \le \Vert T^{mk}\Vert$ and $r(T)=0$.

Given $j,k$, choose $0\le r<m$ with $j+r\equiv k \bmod  m$. The restriction $B_{kj}=T^{r}|H_{j}:H_{j}\to H_{k}$ is a bounded injective intertwiner $B_{kj} S_{j}=S_{k} B_{kj}$. It has dense range: the bounded projection onto $H_{k}$ takes the dense range $T^{r}(H)$ onto $T^{r}(H_{j})$ (for $r=0$ this is just $H_{j})$. Interchanging $j$ and $k$ proves pairwise quasisimilarity. The corresponding formal assertions appear in \nolinkurl{IPSG3B2A.pairwise_bridges}, \nolinkurl{restriction_injective} and \nolinkurl{restriction_spectral_radius_zero}. No bounded inverse, similarity or unitary equivalence is inferred.

For $j\ne k$ use $0<r<m$ as above. For each $\lambda \in \mathbb{C}$ let

\begin{equation}\label{eq:invariant-graphs}
M_{\lambda } = \{x + \lambda  B_{kj} x : x\in H_{j}\}.
\end{equation}

This is the graph of the bounded map $\lambda B_{kj}$ in the closed orthogonal sum $H_{j}\oplus H_{k}$, hence a closed subspace of $H$: projection onto $H_{j}$ recovers $x$, projection onto $H_{k}$ recovers $\lambda B_{kj} x$, and continuity of $B_{kj}$ preserves that relation under limits. Injectivity is not required for graph closedness. It is nonzero, and proper because it has trivial intersection with the nonzero $H_{k}$. The intertwining identity shows $T^{m}$-invariance. If $M_{\lambda }=M_{\mu }$, projecting a graph vector onto $H_{j}$ fixes $x$ and then projection onto $H_{k}$ gives $(\lambda -\mu )B_{kj} x=0$ for every $x$, so $\lambda =\mu$. Nonzeroness of $B_{kj}$ suffices for parameter injectivity; the quasiaffine property is stronger than needed here. The exact graph theorem is \nolinkurl{IPSG3B2B.sector_graphs}, and \nolinkurl{IPSV8Algebra.continuum_invariant_family} gives the complex-parametrised injective family explicitly for Combined and primitive phase. These graphs need not be reducing.

\par\medskip\noindent\claimlabel{Corollary 4.3}For the constructed witnesses, $|\operatorname{Lat} (T)|=2$ and $|\operatorname{Lat} (T^{m})|=2^{\aleph_0}$.

\begin{proof}The preceding graph family gives the lower bound for $\operatorname{Lat} (T^{m})$. A separable Hilbert space has a countable base, so every open subset is determined by a subset of this base. There are at most continuum many open subsets, hence at most continuum many closed subsets and in particular closed linear subspaces. This gives the upper bound, an elementary topological deduction not a separate formal cardinality theorem.\end{proof}

The lattice $\operatorname{Lat} (T^{m})$ contains the Boolean sublattice of $2^{m}$ sector sums and the additional graph family. This is not an exhaustive lattice description. The cardinality contrast reaches the minimum and maximum possible in this space, but continuum many graphs already occur in other reducible situations with nonzero intertwiners. The contribution here is the realisation of these structures together with transitivity of the original generator.

\subsection{Divisor hierarchy}

Suppose $m=dr$ with $d\ge 2$. The same $T$ is covariant under $W=U^{r}$ with primitive phase $\eta =\omega ^{r}$ of order $d$. The unitary $W$ has exact order $d$. Its sector $K_{l}=\ker (W-\eta ^{l} I)$ is the orthogonal sum of the $H_{j}$ for $j\equiv l \bmod  d$. Hence the original grading refines this coarser one. Applying Proposition 4.1 to $W$ gives transitivity of $T^{d}$ on each $K_{l}$. Every $T^{k}$ for which $d \mid  k$ preserves these sectors. For a given positive $k$ with $\gcd (k,m)>1$, we may take $d=\gcd (k,m)$. The formal counterparts are \nolinkurl{IPSG3C1.divisor_data}, \nolinkurl{gcd_data} and \nolinkurl{fine_le_coarse}. These statements do not show transitivity of arbitrary higher powers on each coarser sector, nor that the set of possible grading orders for $T$ consists exactly of divisors of $m$.

\subsection{Constituent existence and restriction of the action}

There is a precise algebraic formulation of the distinction between the carrier and the structure that its action defines. The following four objects should be distinguished:
\[
 H,\qquad (H,T),\qquad (H,T^m),\qquad (H,T,U).
\]
The first specifies the Hilbert space; the second adds the generating action; the third specifies the related power action; the fourth records the generator together with the implementing unitary. They have the same carrier, inner product and topology, but the additional data and the corresponding preservation questions are different. In particular, the third object is determined from the second by taking a power, whereas the fourth requires the existence of a compatible grading. The distinction is not merely a choice of notation. Give $H$ the polynomial-module action $p(z)\cdot x=p(T)x$. Its closed submodules are exactly $\operatorname{Lat} (T)$, and it is therefore topologically simple (no proper nonzero closed submodule). It is not algebraically simple. The range of $T$ is a nonzero dense submodule by the kernel/range argument of Section 4.3; it is proper because a surjective injective bounded $T$ would have a bounded inverse, contradicting its spectrum $\{0\}$. Thus restricting attention to closed submodules is a substantive topological condition.

Restrict the scalars to $\mathbb{C}[z^{m}] \subset  \mathbb{C}[z]$. The carrier $H$ and its Hilbert norm do not change, but the closed submodule lattice becomes $\operatorname{Lat} (T^{m})$. Each $H_{j}$ is a topologically simple closed submodule of that restricted action, and the whole restricted module is not topologically simple. The existence of the sectors is relative to the specified grading; their membership is objectively given by the eigenspaces of $U$. No uniqueness of $U$ or of the grading is required for these module deductions; the following subsection establishes a conditional uniqueness result. The restriction of scalars does not create subspaces: it changes which of the already admissible subspaces are invariant under the specified polynomial action. The spectrum of $T$ and of $T^{m}$ is $\{0\}$, by quasinilpotence and spectral mapping. That coarse spectral datum does not determine their closed invariant-subspace lattices. It is a standard illustration, not a claim that spectral theory supplies no information.

Write $T_{j}=T|H_{j}:H_{j}\to H_{j+1 \bmod  m}$. The global operator acts by these inter-sector maps, so its specification requires the maps relating the constituents, not just the power restrictions within them. Covariance makes each sector stable as part of an ordered pattern, in the precise sense that $T$ sends it into the next sector with dense range there. Invariance of an individual sector under $T^{m}$ is a different property. Quasiaffinities show exact coupling without establishing either inequivalence or equivalence of the internal restrictions. The contrast between the full and restricted action is the structural example intended by the introduction, not a physical claim about change, causation or independently existing objects. This interpretation is a paper-level deduction from Sections 3--4.

\subsection{Rigidity of the implementing unitary}\label{sec:rigidity}

\Needspace{13\baselineskip}
\par\medskip\noindent\claimlabel{Proposition 4.4}Let $T$ be a nonzero transitive bounded operator on $H$, and let $U,U'$ be unitaries such that
\begin{equation}\label{eq:rigid-covariance}
 UTU^*=\omega T=U'T(U')^*,\qquad |\omega|=1.
\end{equation}
Then $U'=\lambda U$ for some $\lambda\in\mathbb{C}$ with $|\lambda|=1$. If also $U^m=(U')^m=I$, then $\lambda^m=1$. In particular, for primitive $\omega$ of order $m$, their eigenspace decompositions agree up to cyclic relabelling.

\begin{proof}
Put $V=U^*U'$. Equation~\eqref{eq:rigid-covariance} gives $VTV^*=U^*(\omega T)U=T$, so $V$ commutes with $T$. Since $V$ is unitary, its inverse $V^*$ also commutes with $T$. The commutant of $T$ is a strongly operator closed unital algebra: if $A_i\to A$ strongly and $A_iT=TA_i$, applying both products to each vector gives $AT=TA$. It therefore contains the strongly closed unital $*$-algebra generated by $V$, since it contains every polynomial in $V,V^*$ and their strong limits. By the spectral theorem for the normal operator $V$, its spectral projections belong to that algebra. The range of any such projection is closed and invariant under $T$, so transitivity makes every spectral projection either zero or $I$. If the spectrum of $V$ contained two distinct points, disjoint relatively open neighbourhoods of them in the spectrum would have nonzero, mutually orthogonal spectral projections (the spectral measure has full support on the spectrum). This contradicts the preceding conclusion. Hence the spectrum is a singleton $\{\lambda\}$ and normality implies $V=\lambda I$. Unitarity gives $|\lambda|=1$, and $U'=\lambda U$. If both $m$th powers are $I$, then $(U')^m=\lambda^m U^m$ gives $\lambda^m=1$. For primitive $\omega$, write $\lambda=\omega^k$; on $H_j$, $U'$ has eigenvalue $\omega^{j+k}$. Thus the labels are shifted modulo $m$ without changing the subspaces.
\end{proof}

This argument was proposed by Claude in the collaborative review and is included as a paper-level deduction, not an additional Lean-verified declaration. It concerns a fixed $T$, fixed phase and realised order in the unitary class. It neither proves existence of the grading nor determines all possible orders or nonunitary implementations. Its significance is that the extra grading data are constrained by the operator: once these covariance conditions are realised, the sector decomposition is not freely selectable beyond relabelling. No historical priority is claimed for this elementary rigidity argument.

\section{The generated radical Banach algebra}

\subsection{Algebraic foundation and radicality}

The closed span of positive powers of $T$ is multiplicatively stable, as finite positive-power polynomials are stable under multiplication and multiplication is jointly continuous. It contains $T$ and is contained in every closed complex subalgebra containing $T$. Hence it is $A_{T}$ as defined above. Similarly $B_{T}$ is the closed unital generated algebra. Both are commutative and complete, and $A_{T}$ is nonzero because $T$ is nonzero. Any common closed invariant subspace for $A_{T}$ is invariant under $T$, so $A_{T}$ is transitive. Equivalently, for $x\ne 0$ the closure of $A_{T} x$ is $H$: it is a nonzero closed invariant linear subspace $(T$ is injective and belongs to $A_{T})$.

Each element of $A_{T}$ commutes with $T$. The kernel/range argument in 4.3 shows that every nonzero element of $A_{T}$ is a quasiaffinity. In particular $ab=0$ for $a\ne 0$ in $A_{T}$ forces $b=0$. This proves the no-zero-divisor property. These general consequences are not specific to the grading.

The unital commutative algebra $B_{T}$ has the inherited operator norm, so the spectral-radius formula gives $r_{B_{T}}(T)=r_{B(H)}(T)=0$. In a commutative unital complex Banach algebra, quasinilpotence is equivalent to membership in the Jacobson radical (see the standard Banach-algebra background in \cite{ref15}). The radical is a closed ideal. It follows that $A_{T}\subset J(B_{T})$, and consequently $I\notin A_{T}$. Since $A_{T}$ is closed, the sum $\mathbb{C}I+A_{T}$ is closed (its image in $B(H)/A_{T}$ is finite-dimensional). It contains all polynomials, so $B_{T}=\mathbb{C}I\oplus A_{T}$ as a vector-space direct sum. If $b=\lambda I+a$ belongs to $J(B_{T})$, then $\lambda I$ belongs to the radical because $a$ does; $\lambda$ must vanish. Hence $J(B_{T})=A_{T}$.

The map from the usual unitisation of $A_{T}$ into $B_{T}, (\lambda ,a)\mapsto \lambda I+a$, is a continuous algebraic bijection between Banach spaces and has bounded inverse. Its scalar map has kernel $A_{T}$. The radical identity therefore implies that $A_{T}$ is radical in its own right; alternatively every $a\in A_{T}$ has zero spectral radius in $B_{T}$, hence $\lim  \Vert a^{n}\Vert ^{1/n}=0$, and the commutative radical criterion applies. No nonzero idempotent belongs to a radical algebra. If $A_{T}$ had an internal identity $e$, then $e^{2}=e$ and $e\ne 0$ since $A_{T}\ne 0$, a contradiction. Here $B(H)/A_{T}$ in the preceding closedness argument denotes only a Banach-space quotient: $A_{T}$ need not be an ideal of $B(H)$. This establishes Theorem 2.1(iii). The formal anchors include \nolinkurl{IPSR1A} (generated algebra and quasiaffinities), \nolinkurl{IPSR1B1} (spectral-radius transfer), \nolinkurl{IPSR1B2.radicalImage_eq_generated} and \nolinkurl{generated_no_idempotent}. The precise formal radical result concerns the embedded radical of $B_{T}$, not an ambient radical or an unverified abstract unitisation API.

\subsection{Fourier projections and exact grade spans}

Let $\alpha (a)=UaU^{-1}$ on $B(H)$. It is a complex-linear isometric algebra automorphism of order dividing $m$. On the generator $\alpha (T)=\omega T$, so $\alpha$ preserves the norm-closed positive-power algebra and $\alpha (T^{n})=\omega ^{n} T^{n}$. For each $j$ in $\{0,\ldots ,m-1\}$, the finite character average

\[
P_{j} = (1/m)\sum _{k=0}^{m-1} \omega ^{-jk} \alpha ^{k}
\]

is a continuous linear map with $\Vert P_{j}(a)\Vert \le \Vert a\Vert$. Reindexing using $\alpha ^{m}=I$ shows $\alpha P_{j}=\omega ^{j} P_{j}$. If $\alpha (a)=\omega ^{l}$ a, then $P_{j}(a)$ is a times $(1/m)\sum _{k} \omega ^{(l-j)k}$, which is 1 for $j=l$ and 0 otherwise by primitive-root orthogonality. Summing over $j$ instead gives $\sum _{j} P_{j}=I$ on the vector space $B(H)$. In particular these are projections with pairwise zero compositions for different indices.

Each $A_{j}$ is closed, since it is the intersection of $A_{T}$ with the kernel of a continuous linear map $\alpha -\omega ^{j} I$. The projections preserve $A_{T}$, land in $A_{j}$ and recover each component. For any $a\in A_{T}, a=\sum _{j} P_{j}(a)$, and applying $P_{l}$ to any such decomposition proves uniqueness. Thus $A_{T}$ is the finite internal direct sum of these spaces. For $a\in A_{i}$ and $b\in A_{j}, \alpha (ab)=\alpha (a)\alpha (b)=\omega ^{i+j}ab$. This proves the grading multiplication law.

Let $L_{j}$ be the closed linear span of the positive powers with exponents congruent to $j$ modulo $m$. Every such power is in $A_{j}$, so $L_{j}\subset A_{j}$ by closedness. Conversely for $a\in A_{j}$, choose positive-power polynomials $p_{n}(T)\to a$ in norm. Applying $P_{j}$ yields $P_{j}(p_{n}(T))\to P_{j}(a)=a$, with every approximant a finite linear combination of powers of the indicated congruence class. Hence $a\in L_{j}$. This proves the exact span equality and, at $j=0$,

\[
F=A_{0}=\overline{\operatorname{span}\{T^{m},T^{2m},\ldots \}}=A_{T^{m}}.
\]

For $j>0, T^{j}\ne 0$ lies in $A_{j}$, and for $j=0, T^{m}\ne 0$ does. Therefore each projection fixes a nonzero element of $A_{T}$. Its operator norm is at least one on $A_{T}$ and hence on $B(H)$, while the average gave the upper bound one on both. Finally $\Vert a\Vert \le \sum _{j}\Vert P_{j}(a)\Vert$ by decomposition, and each summand has norm at most $\Vert a\Vert$. This establishes $(v)$. The exact formal anchors are \nolinkurl{IPSR2B1} (homogeneous spaces and products), \nolinkurl{IPSR2B2A.homogeneous_decomposition}, \nolinkurl{IPSR2B2B.homogeneous_eq_gradeSpanClosure} and \nolinkurl{fixed_eq_generated_power}, \nolinkurl{IPSR2C2.projection_contract}, \nolinkurl{projection_norm_one}, \nolinkurl{projection_sharp_generated} and \nolinkurl{decomposition_norm_bounds}. The direct sum is finite and topological; no claim about an infinite polynomial expansion is necessary.

\subsection{Fixed algebra and faithful sector actions}

By Section 5.2, $F$ is closed, a subalgebra, and nonzero because it contains $T^{m}$. It is proper: $\alpha (T)=\omega T\ne T$ for $\omega$ primitive and $m\ge 2$, so $T\notin F$. Every element commuting with $U$ preserves each $H_{j}$. The restriction $\rho _{j}:F\to B(H_{j})$ is consequently a contractive algebra homomorphism. If $\rho _{j}(a)=\rho _{j}(b)$, then $a-b$ annihilates the nonzero $H_{j}$. By the quasiaffinity property of nonzero generated elements this implies $a=b$. Thus the representation is faithful. A closed subspace of $H_{j}$ invariant under $\rho _{j}(F)$ must be invariant under $T^{m}|H_{j}$, so Proposition 4.1 proves transitivity of the image. This establishes $(iv)$ and completes the mathematical deductions in Theorem 2.1.

The injectivity property in Section 4.3 gives the stronger, grading-independent separation statement: for every $x\ne 0$ and $a,b\in A_T$, equality $ax=bx$ implies $a=b$, since otherwise $a-b$ would be a nonzero injective operator annihilating $x$. This paper-level observation concerns identifiability, not stable reconstruction; no lower bound for $a\mapsto ax$ is asserted. What the grading adds is a family of faithful algebra homomorphisms $\rho_j$ whose images act transitively within the corresponding proper sectors. We do not prove that $\rho _{j}(F)$ is closed in operator norm, that $\rho _{j}$ is bounded below or that it is isometric. In fact $F$ is not an ideal in $A_{T}$, as the following corollary shows. The exact fixed-algebra and sector-faithfulness results are in \nolinkurl{IPSR2A} and \nolinkurl{IPSR2B2B}; the same witnesses appear in the Combined structure of \nolinkurl{IPSR2C1} and the arbitrary-order theorem of \nolinkurl{IPSR2C2}.

\subsection{Non-ideality of the fixed algebra}

\par\medskip\noindent\claimlabel{Corollary 5.1}$F$ is neither a left nor a right ideal of $A_{T}$.

\begin{proof}$T\in A_{T}$ and $T^{m}\in F$, but $T^{m+1}$ has grade one. It is nonzero by injectivity of $T$, and grade one intersects grade zero trivially since $\omega \ne 1$. Thus $TT^{m}\notin F$. Commutativity gives failure on both sides.\end{proof}

The product witness is formally accepted as \nolinkurl{IPSV8Algebra.fixed_not_ideal_witness}. Non-ideality is the corresponding elementary consequence. This illustrates why invariance under a restricted action is not closure under multiplication by the full generator.

\subsection{Collective norm recovery}

\par\medskip\noindent\claimlabel{Corollary 5.2}The joint restriction map $\rho :F\to \prod _{j=0}^{m-1} B(H_{j}), a\mapsto (\rho _{j}(a))_{j}$, is an isometric algebra representation for the maximum norm. In particular

\[
\Vert a\Vert =\max _{0\le j<m} \Vert \rho _{j}(a)\Vert    (a\in F).
\]

\begin{proof}Every $a\in F$ preserves each sector. If $x=\sum _{j} x_{j}$ is its orthogonal decomposition and $C=\max _{j} \Vert \rho _{j}(a)\Vert$, the Pythagorean identity gives

\[
\Vert ax\Vert ^{2}=\sum _{j} \Vert \rho _{j}(a)x_{j}\Vert ^{2}\le C^{2}\sum _{j}\Vert x_{j}\Vert ^{2}=C^{2}\Vert x\Vert ^{2}.
\]

Hence $\Vert a\Vert \le C$; the reverse inequality is restriction contractivity.\end{proof}

The formal anchor \nolinkurl{IPSV8Collective.collective_norm_bound_iff} proves equivalence of the global upper bound $\Vert a\Vert \le C$ and all local bounds $\Vert \operatorname{sectorRestriction} (c,T,U,V,a,h,ha,j)\Vert \le C$ for $C\ge 0$ and $j<c.m$, with Combined witness $h$ and fixed membership $ha$. \nolinkurl{IPSV8Collective.sectorRestriction} defines the actual bounded map between the sector subtypes, and \nolinkurl{sectorRestriction_contract} proves the individual upper bound. The finite maximum formula is a deduction from this equivalence, not its literal formal statement. It is the standard norm identity for an orthogonal block-diagonal operator and therefore does not establish an original general norm theorem or individual isometry of the representations. The fixed algebra acts internally within the constituents and the collective norm is recovered from those actions. By contrast, the generating operator acts between them. These are two distinct senses in which information about a whole is supplied by its constituent maps.

\subsection{Divisor subalgebras}

For a positive divisor $d$ of $m$ put $B_{d}=A_{T^{d}}$, using $B_{d}$ here only for these nonunital divisor algebras, not the unital $B_{T}$. The exact grade spans give

\[
B_{d}=\oplus _{0\le j<m, d|j} A_{j}.
\]

Indeed each positive exponent congruent to a multiple of $d$ modulo $m$ is itself divisible by $d$, and every positive multiple of $d$ belongs to such a congruence class. Finite Fourier decomposition and closedness of its component ranges give both inclusions. Uniqueness of the homogeneous components implies $B_{d}\cap B_{e}=B_{\operatorname{lcm} (d,e)}$ for positive $d,e$ dividing $m$. This is an elementary paper-level consequence of the formal grade-span theorem. It does not classify every algebra generated by a power or every grading order of a fixed operator.

\section{Obstruction to a strongly continuous isometric circle grading}

The finite cyclic grading can have any prescribed finite order. In contrast, a full continuous circle grading of the following kind is impossible. This is a separate general theorem; the proof does not require the finite-block construction, quasinilpotence or the existence of a finite grading.

\par\medskip\noindent\claimlabel{Theorem 6.1}Let $T\ne 0$ be a bounded operator on $H$ with $\operatorname{Lat} (T)=\{0,H\}$. There is no strongly continuous representation $W:\mathbb{T}\to B(H)$ satisfying $W(1)=I, W(zw)=W(z)W(w), \Vert W(z)x\Vert =\Vert x\Vert$ for all $z$ and $x$, and $W(z)T=zTW(z)$ for all $z\in \mathbb{T}$.

\begin{proof}Every $W(z)$ is unitary, since it is isometric and has inverse $W(z^{-1})$. Write $\mu$ for normalised Haar measure on the circle. For $x\ne 0$ and each integer $l$, define the vector Fourier coefficient

\[
x_{l} = \int _{\mathbb{T}} z^{-l} W(z)x d\mu (z).
\]

The integrand is continuous as an $H$-valued function by strong continuity, so the integral exists. Translation invariance of $\mu$ and the representation identity give $W(w)x_{l}=w^{l} x_{l}$. At least one coefficient is nonzero: if all vanish, every scalar continuous function $z\mapsto \langle y,W(z)x\rangle$ (with our convention linear in the second variable) has all Fourier coefficients zero, because the continuous linear functional $u\mapsto \langle y,u\rangle$ commutes with the Bochner integral. Scalar Fourier uniqueness (see \cite{ref16}) gives zero identically for every $y$, which at $z=1$ would imply $x=0$. Fix a nonzero weight vector $v=x_{l}$. Distinct integer weights are orthogonal: for weights $l$ and $k$, choose $w$ such that $w^{l-k}\ne 1$ and use unitarity. As $T$ commutes with itself, the kernel/range argument of 4.3 gives injectivity. Consequently $Tv\ne 0$. Covariance gives $W(z)T^{n} v=z^{l+n}T^{n} v$ for each $n\ge 1$. Each $T^{n} v$ is orthogonal to $v$. The closed linear span of $\{T^{n} v:n\ge 1\}$ is nonzero, $T$-invariant and contained in the proper closed space $v^{\perp }$. This contradicts $\operatorname{Lat} (T)=\{0,H\}$.\end{proof}

The formal anchors are \nolinkurl{IPSG3C2A} and \nolinkurl{IPSG3C2B.no_strong_circle_grading_of_nonzero}, using character translation and scalar Fourier uniqueness. The proof relies on an integer spectrum of weights for a genuine, strongly continuous isometric representation of the circle; finite cyclic weights wrap around and do not give the same forward-tail obstruction. As an elementary paper-level remark, the same proof excludes covariance $W(z)T=z^kTW(z)$ for every nonzero integer $k$: the forward weights are $l+nk$, which never return to $l$ for $n\geq1$. If $k=0$, each $W(z)$ is a unitary in the commutant of $T$. Its spectral projections commute with $T$ (by the spectral theorem, since $T$ commutes with the unitary and its inverse), so transitivity forces those projections to be zero or identity and hence $W(z)$ to be scalar. Strong continuity and the representation law then give $W(z)=z^a I$ for some integer $a$. Thus scalar character representations are the only degree-zero possibilities. These observations are not separate Lean declarations. We do not rule out unrelated finite gradings of the same operator, projective actions, arbitrary non-isometric actions or abstract algebra gradings. In particular the theorem concerns an implementing representation of the whole circle, not merely a single unitary implementing an individual rotation. The contrast identifies the precise role of the transformation group in this proof: forward weights in $\mathbb{Z}$ cannot return to the starting character, whereas forward weights in $\mathbb{Z}/m\mathbb{Z}$ do. This does not assert that finite order alone guarantees transitivity. The theorem should be stated with its exact hypotheses rather than as a general prohibition on continuous symmetry.

\section{Literature relationship and boundaries of the present contribution}

\subsection{Construction and historical square problem}

The original invariant-subspace counterexample is the contribution of Claude (Anthropic) \cite{ref1}. Our construction-specific work is the congruence padding, homogeneous boundary correction, compatible endpoint embeddings and graded finite-block tower, with its retained terminal-power witnesses and unchanged analytic exclusion mechanism. The original paper explicitly acknowledges inspiration from the construction in OpenAI \cite{ref9}, through Xie's account \cite[§9.4.3]{ref17}. We retain that attribution to the upstream paper's stated inspiration, not an independent claim about the historical genesis of its proof. The existence theorem of \cite{ref1} does not by itself imply the simultaneous properties of Theorem 2.1; the actual construction machinery is used.

Read's earlier Banach-space work \cite{ref3,ref8} supplies essential precedents for both transitivity and quasinilpotence. Powers of transitive operators need not behave uniformly; compare the contrasting $\ell ^{1}$ constructions discussed in \cite{ref5} and the analytic-germ result of Gallardo-Gutiérrez and Read \cite{ref18}. The Banach-space results are not asserted to transport to Hilbert space. Hadwin \cite{ref19} gives an earlier linear-transformation example whose square lacks dense range (Theorem B); that phenomenon cannot occur for an everywhere-defined bounded transitive operator, since its range and the range of every positive power are dense. Foias, Jung, Ko and Pearcy \cite[Theorems 1.1 and 5.1]{ref4} study the block square root $A_S(x,y)=(y,Sx)$, whose square is $S\oplus S$. For transitive $S$, their Theorem 5.1 characterises nontransitivity of $A_S$ by the existence of quasiaffinities $V_1,V_2$ and bounded operators $G_1,G_2$ satisfying
\[
V_1G_1^2=SV_1,\qquad G_2^2V_2=V_2S,\qquad (V_2V_1)G_1=G_2(V_2V_1).
\]
Their Theorem 1.1 consequently gives a disjunction: if a transitive operator exists, either Halmos's square implication fails, or every transitive operator has this intertwining property. The existence of an arbitrary transitive $S$ alone does not settle which alternative holds by that theorem. Our route constructs the prescribed cyclic covariance within the tower for which transitivity is proved; it does not require proving transitivity of $A_S$ for arbitrary $S$. This identifies a difference in the proof route, not a claim that no other reduction or construction can yield the square consequence. In the order-two instance the two sector restrictions of $T$ are quasiaffinities; neither bounded inverses nor identification of the two power restrictions up to similarity is asserted.

The nonzero-shift hypothesis of the quasinilpotent shifted-power theorem in \cite[Theorem 2.1]{ref5} is essential to the comparison with our pure-power examples. Neither the pure square nor the other pure powers constructed here fall under a hypothesis requiring a nonzero shift; likewise the pure square has no nonzero linear term as a polynomial in $T$. We do not treat the negative pure-power examples as counterexamples to those results. A full general reduction between the square questions and the invariant subspace problem is not proved here.

\subsection{Quasinilpotence and established general consequences}

Badea \cite{ref6} and Nayak \cite{ref7} also obtain quasinilpotence by conditions on the perturbations. We do not claim priority for quasinilpotence or numerical superiority of our construction-dimension bound. Tradacete \cite{ref11} studies positivity-compatible transitivity on $L^{2}[0,1]$, an additional structure different from prescribed cyclic covariance. No claim about whether positivity entails or excludes our grading follows from that comparison. The complete comparative analysis of these contemporary constructions remains open in this account.

The quasiaffinity, radicality, character-projection, invariant-graph and direct-sum norm arguments use familiar mathematical techniques, included here to make the dependencies explicit. Peters \cite{ref12} studies singly generated radical operator algebras and gauge actions using Fourier analysis. We distinguish the standard Fourier machinery from the simultaneous realisation in a transitive graded example; an abstract algebra gauge action need not have the particular spatial implementation studied here. The circle obstruction sits in the literature on circular and strongly circular operators \cite{ref13,ref14}, and no claim of priority for the Fourier-weight argument is made. Its precise hypotheses are given in Section 6. The related question of an ordinary circularity obstruction, without assuming a strongly continuous unitary implementation, is not included as an additional result. The distinction between a transitive commutant and transitivity of the operator itself is relevant to \cite{ref9}.

\subsection{Scope of the contribution}

The scope of the construction is prescribed finite cyclic order and the simultaneous properties of Theorem 2.1; historical precedence is not asserted. It neither gives a classification of the full invariant lattice of $T^{m}$ nor determines similarity of sector restrictions, the possible orders for a single $T$, all ideals of $A_{T}$, bounded approximate identities, or the closedness of the images of the individual faithful sector representations. Factorisation and prime-ideal questions (for background see \cite{ref10}) are not settled here. The philosophical argument is constructive: the formal example permits a more precise distinction between constituent existence, action-relative invariance and relational organisation. No historical philosophical opponent, empirical physical theory or metaphysical interpretation is assumed in the mathematical proof.

\section{Formal verification and reproducibility}

The mathematical development is in Lean 4, with the upstream Anthropic project and Mathlib pinned. The complete reproducibility package is publicly deposited at Zenodo \cite{ref24}, with a public GitHub source mirror at an authenticated commit \cite{ref25}. The following table gives the principal declaration anchors; the published package includes the theorem-to-declaration crosswalk, authenticated extension sources, dependency pins, reproduction instructions and recorded verification evidence.

\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.65\textwidth}@{}}

\toprule

\textbf{Result} & \textbf{Declaration anchors} \\ \midrule \endfirsthead

\toprule \textbf{Result} & \textbf{Declaration anchors} \\ \midrule \endhead

\bottomrule \endfoot

Construction input & \nolinkurl{IspMinimal.exists_multipliers_graded} (\nolinkurl{IPSG1A.lean}); \nolinkurl{IPSG1B2.exists_S_graded}; \nolinkurl{IPSG1C.lemma2_graded_witnessed} \\

Imported analytic estimates & \nolinkurl{IspMinimal.qual_reach}; \nolinkurl{IspMinimal.reach_of_qual}; \nolinkurl{IspMinimal.split} (upstream \nolinkurl{Minimal/Lemma2Reach.lean} and \nolinkurl{Minimal/Lemma2Split.lean}) \\

Imported limit mechanism & \nolinkurl{IspMinimal.Tower.exists_limit_op}; \nolinkurl{IspMinimal.Tower.isLimit_of_inter}; \nolinkurl{IspMinimal.Tower.fibers}; \nolinkurl{IspMinimal.Tower.splitting}; \nolinkurl{IspMinimal.Tower.limit_step}; \nolinkurl{IspMinimal.Tower.no_invariant_subspace} \\

Graded tower and covariance & \nolinkurl{IPSG2A.GLevel}; \nolinkurl{IPSG2A.GLink}; \nolinkurl{IPSG2B.exists_graded_limit} \\

Quantitative graded existence & \nolinkurl{IPSG2C.exists_quantitative_graded} \\

Orthogonal infinite sectors & \nolinkurl{IPSG3A2.exists_orthogonal_infinite_sectors} \\

Sector transitivity & \nolinkurl{IPSG3B1.sector_transitive} \\

Sector bridges and graphs & \nolinkurl{IPSG3B2A.pairwise_bridges}; \nolinkurl{IPSG3B2B.sector_graphs} \\

Divisor hierarchy & \nolinkurl{IPSG3C1.divisor_data}; \nolinkurl{IPSG3C1.gcd_data}; \nolinkurl{IPSG3C1.fine_le_coarse} \\

General circle obstruction & \nolinkurl{IPSG3C2B.no_strong_circle_grading_of_nonzero} \\

Quantitative ungraded existence (separate) & \nolinkurl{IPSQ6.exists_quantitative_quasinilpotent} \\

Radical identity & \nolinkurl{IPSR1B2.radicalImage_eq_generated} \\

Faithfulness & \nolinkurl{IPSR2A.fixed_sector_faithful} \\

Fourier decomposition & \nolinkurl{IPSR2B2A.homogeneous_decomposition} \\

Grade-span equality & \nolinkurl{IPSR2B2B.homogeneous_eq_gradeSpanClosure} \\

Fixed-algebra equality & \nolinkurl{IPSR2B2B.fixed_eq_generated_power} \\

Combined properties & \nolinkurl{IPSR2C1.Combined}; \nolinkurl{IPSR2C1.exists_combined} \\

Arbitrary-order specification & \nolinkurl{IPSR2C2.exists_primitive_spec} \\

Sharp projection bound & \nolinkurl{IPSR2C2.projection_norm_one}; \nolinkurl{IPSR2C2.projection_sharp_generated} \\

Simultaneous existence for every order & \nolinkurl{IPSR2C2.exists_combined_every_order} \\

Direct square existence $(m=2)$ & \nolinkurl{IPSV8Square.squareSpec}; \nolinkurl{IPSV8Square.squareSpec_primitive}; \nolinkurl{IPSV8Square.exists_square_reducing_pair} \\

Non-ideality product witness (general $m$ under Combined and primitive phase) & \nolinkurl{IPSV8Algebra.fixed_not_ideal_witness} \\

Complex-parametrised invariant family (general $m$ under Combined and primitive phase) & \nolinkurl{IPSV8Algebra.continuum_invariant_family} \\

Collective norm equivalence (general $m$ under Combined and fixed membership) & \nolinkurl{IPSV8Collective.orthogonal_sum_norm_sq}; \nolinkurl{IPSV8Collective.sectorRestriction}; \nolinkurl{IPSV8Collective.sectorRestriction_contract}; \nolinkurl{IPSV8Collective.collective_norm_bound_iff} \\

Nonzero generated elements and idempotents & \nolinkurl{IPSR1A.generated_quasiaffinity}; \nolinkurl{IPSR1B2.generated_no_idempotent} \\

\end{longtable}

The central bundled formal theorem is the following (verbatim type; declarations are defined in the cited source):

\Needspace{16\baselineskip}
\begin{lstlisting}[style=lean]
theorem exists_combined_every_order (m : ℕ) (hm : 1 < m) :
    ∃ (c : GradeSpec) (T U V : Op), c.m = m ∧
      (∀ k : ℕ, 0 < k → k < c.m → c.ω ^ k ≠ 1) ∧
      Combined c T U V ∧
      (∀ j : ℕ, ∀ a : Op, ‖projection c U V j a‖ ≤ ‖a‖) ∧
      (∀ j < c.m, ∃ a ∈ generated T, a ≠ 0 ∧ projection c U V j a = a) ∧
      (∀ a ∈ generated T, ‖a‖ ≤ ∑ j ∈ Finset.range c.m, ‖projection c U V j a‖)
\end{lstlisting}

Here $V$ denotes $U^{-1}$, and Op is $\ell ^{2}\to L[\mathbb{C}]\ell ^{2}$. The Combined structure records 39 properties, including the quantitative bound, trivial invariant-subspace lattice, sector decomposition and infinitude, radical identity, fixed algebra and faithful sector actions, and exact homogeneous decomposition. Its existence proof uses a single choice of witnesses. The displayed theorem includes projection contractivity and a nonzero fixed witness for each grade; the separate declarations \nolinkurl{IPSR2C2.projection_norm_one} and \nolinkurl{IPSR2C2.projection_sharp_generated} supply the corresponding norm-one assertions. Individual corollaries in this paper are either separately formalised as listed or explicitly deduced from those properties. The square theorem has a separate V8 anchor; the ordinary-language reducing-space conclusion follows from its stated orthogonal decomposition and invariance. Hyperinvariance for all positive powers, continuum upper bound, intrinsic radicality through unitisation, finite maximum norm formula, topological module interpretation, divisor algebra intersections, single-vector separation, Proposition 4.4 on grading rigidity and the integer-degree circle remarks are readable deductions, not additional counted Lean declarations. Non-vacuity for the general-order conditional corollaries is supplied by \nolinkurl{exists_combined_every_order} with the same $T,U,V$ and primitive phase.

The recorded extension environment is Lean 4.34.1 (\nolinkurl{5045d0056413266e57c625dcd7c365b10e377c52}), upstream commit \nolinkurl{6bb031d7ecd6f25331359cd20e5d4333f389da9b} and Mathlib \nolinkurl{d13f23b723b8a846827a245b89c10fc7d3f11612}. The original 32 extension modules and 327 designated declarations underwent a pinned Linux source-only reconstruction, including the upstream development and Mathlib, without requesting downloaded Mathlib build caches. Matching selections of the original proof-export stream from the reconstructed and authenticated historical compiled modules were byte-identical (437,001,204 bytes). The exact axiom-set comparison matched all 327 designated declarations, and the independent Nanoda kernel checked 60,807 declarations in the exported closure without error. This correspondence concerns the exported proof data, not binary identity of platform-dependent objects or independent verification of the exporter itself.

The subsequent three V8 modules were compiled on the Mac against the authenticated original baseline, not separately rebuilt from source on Linux. The complete extended export covers 35 extension modules and 336 designated declarations $(284$ theorems, 47 definitions, five inductive types). All nine V8 targets are included. The extended comparison of original declaration types, ignoring bound-variable names, matched $327/327$; this is distinct from the original same-selection byte identity and does not certify identity of the extended proof bodies with earlier proof bodies. The independent Nanoda run checked 60,844 declarations, including the dependency closure of the 336 designated targets, with no errors and under the permitted axiom policy Classical.choice, Quot.sound and propext. No unexpected exported axiom was reported; in particular no sorryAx was admitted in the checked closure. The checked export contains the upstream declarations used here, including \nolinkurl{IspMinimal.Tower.no_invariant_subspace}, the fibre and splitting lemmas, the limit mechanism and the Reach/Split estimates listed in the table. This establishes kernel coverage of these imported proofs, not semantic fidelity of their prose interpretation. The extended proof export comprises 437,294,289 bytes (SHA-256 \nolinkurl{40e8c9e4eefa5bfdcef1acfb6e83189a29b5b8ef17abf846a91e9cb451902ed7}). The Lean theorem statements and the proof-checking results do not by themselves certify semantic fidelity of every prose sentence, historical originality or external human review. The counts include intermediate lemmas, definitions and imported dependencies, not counts of new mathematical discoveries. The published package distinguishes formal declarations from paper-level deductions and retains the pinned dependencies, toolchain, axiom audits and independent proof-checking evidence.

\paragraph{Public reproducibility materials.} The authoritative versioned archive is \nolinkurl{IPS_ISP_PUBLIC_REPRODUCIBILITY_CANDIDATE_v003.zip}, deposited at Zenodo \cite{ref24} (DOI: \url{https://doi.org/10.5281/zenodo.24954937}). Its SHA-256 digest is
\begin{quote}\small
\nolinkurl{083de793dc479c730b6aafa34026747a90b23e09f5c4e7a4a1bfef8897f5ad55}.
\end{quote}
The author verified the exact digest of the publicly downloaded archive. The accompanying public source mirror \cite{ref25} is at \url{https://github.com/JonPSendall/finite-cyclic-gradings}, authenticated at commit \nolinkurl{60498b914d949a3c6b417a4c8b81765d7620484a}. The mirror retains the relative file structure, sources, scripts, crosswalk and supporting records, but omits the 437,294,289-byte \nolinkurl{evidence/EXTENDED_336.ndjson} proof export, which is available in the complete Zenodo archive. The unchanged full-package manifest requires that payload for complete verification.

For reproduction, extract the complete Zenodo archive and follow its \nolinkurl{README.md}. The supplied \nolinkurl{verify_package.py} checks the package manifest; \nolinkurl{build.sh} specifies the pinned source-only build and fresh axiom and declaration checks; \nolinkurl{THEOREM_CROSSWALK.md} identifies the formal correspondences and paper-level deductions. The recorded Nanoda revision and configuration are documented in the README and \nolinkurl{nanoda_config.json}; the package includes the checked proof export and supporting evidence. The portable reproduction scripts were assembled from the recorded execution procedures and have not been executed end-to-end. Public deposition and archive integrity verification do not constitute a new source rebuild, proof export or kernel check. The verification results reported above concern the historical recorded executions.

Mathematical discovery, formal deductive verification, independent kernel checking, semantic correspondence between formal statements and prose, human mathematical understanding, and historical originality are distinct epistemic achievements. In this AI-assisted development, a suggested construction or proof is a discovery candidate, while acceptance by Lean establishes derivability of the formal statement in the specified environment. A second kernel checks the exported proof data under its own implementation, without thereby deciding whether the formal definitions capture the intended informal claim. That correspondence requires scrutiny of the statements, hypotheses and interpretation. Human understanding involves the ability to explain and assess why the arguments apply; it is not established by declaration counts or successful execution alone. Historical originality requires a separate comparison with prior work. Conventional mathematical review and independent kernel checking perform distinct and non-substitutable functions. Kernel checking establishes deductive validity of specified formal statements relative to the recorded logical environment, while conventional scrutiny addresses mathematical interpretation, appropriateness of definitions, explanatory understanding and the relationship between the formal results and the wider literature. Neither function automatically subsumes the other. The recorded checks constitute a positive component of mathematical assurance; they are not independent human expert review. The wider epistemology of AI-assisted discovery is not pursued here.

\section{Constitutive constraints and relational organisation}\label{sec:philosophy}

\subsection{Structural non-exhaustion}

The question in the introduction can now be answered by a constructive existence result rather than an appeal to a general metaphor of wholeness. Theorem 2.1 and Corollary 4.3 give, for each prescribed finite $m\geq2$, a single witness with
\begin{equation}\label{eq:lattice-contrast}
 |\operatorname{Lat}(T)|=2,
 \qquad |\operatorname{Lat}(T^m)|=2^{\aleph_0},
 \qquad H=\bigoplus_{j=0}^{m-1}H_j.
\end{equation}
Each $H_j$ is infinite-dimensional and internally transitive under the restricted power. Thus maximal action-relative indivisibility, in the precise sense of triviality of the closed invariant-subspace lattice, does not preclude a differentiated orthogonal organisation. The result does not mean that a whole with no parts has parts. Rather, existence as a closed subspace, and existence as a closed subspace invariant under $T$, are different predicates. The mathematical construction refutes the universal implication from topological simplicity of a generator to absence of nontrivial finite cyclic grading, not a proposition attributed to a particular philosophical author.

The contrast in \eqref{eq:lattice-contrast} is stronger than an illustration based on unrelated operators: the power, the sectors and the generator are related through the same witnesses. It is also weaker than a classification of the lattice or a numerical measure of organisational complexity. The two cardinalities are extremal on the separable infinite-dimensional carrier, but cardinality alone does not capture the structure of its invariant subspaces. The singleton spectra of $T$ and $T^m$ likewise fail to distinguish their lattices. The point is that different structural descriptors answer different questions, not that any one of these descriptors is without mathematical value.

\subsection{Independent invariance and relational persistence}

In the constructed examples none of the sectors $H_j$ is $T$-invariant. Nevertheless the maps $T_j=T|H_j$ satisfy
\[
 T(H_j)\subseteq H_{j+1\bmod m},\qquad
 \overline{T(H_j)}=H_{j+1\bmod m},\qquad
 T_jS_j=S_{j+1\bmod m}T_j.
\]
The round-trip composition of the $m$ successive inter-sector maps beginning at $H_j$ is $S_j$. Hence the relations among the constituents exhibit an exact cyclic pattern even though an individual constituent is not preserved by the generator. By contrast $T^m$ preserves each sector. Preserving an organisation is not identical to preserving each constituent separately. Here ``persistence'' means the preservation of this specified relational pattern under the mathematical action; it does not imply physical time, recurrence of an individual vector, or dynamical stability in a physical system.

The constituent restrictions and the maps between constituents are complementary structural data. For a fixed-algebra element the joint internal restrictions determine the whole operator and recover its norm by Corollary 5.2. For the generator, the inter-sector maps themselves specify its action on the orthogonal sum. This does not establish that the internal restrictions are inequivalent, nor that the whole cannot be reconstructed from any other choice of data. It identifies precisely what the two descriptions record. In particular dense range is not surjectivity, and quasiaffinities need not have bounded inverses.

\subsection{Constitutive specification}

We use constitutive specification in a restricted mathematical and methodological sense. The carrier, admissible constituent class, topology, family of transformations and preservation relation jointly determine the question of invariance. For fixed admissible closed subspaces, write $\operatorname{Inv}(\mathcal S)$ for the family invariant under every member of a set $\mathcal S$ of operators. Then
\[
 \mathcal S_1\subseteq\mathcal S_2
 \quad\Longrightarrow\quad
 \operatorname{Inv}(\mathcal S_2)\subseteq\operatorname{Inv}(\mathcal S_1).
\]
Consequently absence of nontrivial invariant subspaces under the smaller family entails absence under the larger family, but not conversely. Here $\mathcal S_1=\{T^{mn}:n\geq0\}$ and $\mathcal S_2=\{T^n:n\geq0\}$ provide the strict inclusion of invariant families in the constructed example. The order-reversing principle is elementary; the contribution lies in the exact compatibility realised under transitivity and the further constraints on that realisation.

One might object that the comparison simply changes the operator. Indeed $(H,T)$ and $(H,T^m)$ are different structured objects. But restriction of scalars specifies precisely what is changed and what is retained, and neither changes the topology nor introduces a new carrier. The resulting mathematical facts are not observer-dependent. An inference from the absence of a particular class of invariant structures to the absence of all forms of organisation would omit the preservation condition on which the first judgement depends. This methodological conclusion is not an ontological thesis that the constituents are brought into existence by specifying a restricted action.

\subsection{Relational determination and rigidity}

An important qualification to the preceding comparison is that the grading is additional structure, not an arbitrary decomposition chosen after the construction. Existence of a compatible $U$ must be established, and Proposition 4.4 then constrains its possible replacements. At fixed $T$, phase and realised order, any implementing unitary in the stated class differs only by a root-of-unity scalar, so the unlabelled sector decomposition is unique. The labels remain conventional, but the subspaces in that class do not. This is a conditional determination result; it does not settle the set of all possible grading orders or alternative notions of grading. The continuous circle obstruction further shows that compatibility depends on the character structure of the action: finite cyclic weights recur modulo $m$, while the forward integer weights in the circle argument do not return to their initial weight.

This determination is distinct from the single-vector separation property of Section 5.3. The latter concerns injectivity of $a\mapsto ax$ for fixed nonzero $x$ and $a\in A_T$, and sector faithfulness concerns injectivity of the fixed-algebra restriction. Neither follows from, nor is needed for, uniqueness of an implementing unitary. None of these injectivity statements by itself proves a bounded inverse, a quantitative stability estimate, or reconstruction from finite observations. The collective norm formula is an exact stability statement for joint restriction in the maximum norm, not a claim of stable recovery from a single sector or a single vector.

\subsection{Limits of philosophical transfer}

These results give a mathematical example relevant to debates about differentiation, structure and whole--part relations. They complement transformation-relative approaches by exhibiting an extreme case where failure of constituent invariance coexists with a constrained relational pattern. They do not decide the metaphysical status of mathematical objects in structuralism or the epistemological and ontological alternatives discussed in structural realism. Nor does a closed invariant subspace automatically correspond to a physical or mereological part. Schaffer's priority monism explicitly distinguishes the existence of parts from their fundamentality and concerns concrete objects \cite[pp.~31--35]{ref23}. Our result concerns neither metaphysical grounding nor concrete parthood. Whether a whole is metaphysically prior to its parts is a distinct question from whether a bounded operator preserves their corresponding subspaces.

\Needspace{8\baselineskip}
Any transfer to physical theory would require a justified correspondence between the mathematical carrier and physical states, between the operator action and physical processes, and between closed invariant subspaces and the intended physical constituents. It would also require reasons why the imposed covariance and topology are appropriate to the intended system. No such bridge is supplied here. The construction therefore establishes neither a physical mechanism nor a theory of time, consciousness or general metaphysical constitution. Its philosophical contribution is an exact compatibility and limitation result within a specified mathematical setting, not a general proof of ontological dependence.

\Needspace{9\baselineskip}
\section{Conclusion}

The philosophical question posed in the introduction motivated the selection and construction of the mathematical properties proved here. The construction answers it affirmatively: exact relational organisation can coexist with the absence of proper nonzero closed constituents invariant under the generating action. The topological module over $\mathbb{C}[z]$ is simple in the closed-submodule sense, but restriction to $\mathbb{C}[z^{m}]$ yields internally transitive reducing sectors and many other invariant subspaces. The carrier has not changed. The preservation conditions have. Constituent existence, independent invariance under a specified action and exact organisation through relations are thus distinct properties.

The same generator realises a graded radical Banach algebra in which the fixed algebra has faithful internal sector representations, is not an ideal, and has the usual collective maximum-norm recovery. The generator itself is specified by maps between sectors. The circle obstruction gives a precise limitation on the kind of spatial covariance compatible with transitivity. These facts motivate further study of which structural constraints are compatible with transitive operators. They supply mathematical content for a philosophical account of structural differentiation without requiring an independent ontological thesis. The conditional rigidity proposition additionally establishes uniqueness of the unlabelled decomposition within the specified unitary class, independently of the existence proof. The argument proceeds from structural existence, through action-relative differentiation and relational organisation, to structural determination. Structural determination need not be independent of constitutive conditions to be objective. Independently invariant closed constituents under the generating action are not a necessary condition for exact relational organisation. The constructed operators demonstrate this compatibility, while rigidity establishes that, for a fixed operator, covariance phase and realised order within the specified unitary class, the sector organisation is constrained by the operator rather than arbitrarily imposed upon it. This compatibility is established by construction, not by changing the meaning of invariance mid-argument. None of these results establishes that physical systems follow this construction or that an observed absence of parts in a physical system is evidence of a hidden cyclic structure.

\Needspace{8\baselineskip}
\section*{Acknowledgements and contribution statement}

We acknowledge Claude (Anthropic) for the original construction and formalisation on which this work depends, including its acknowledged inspiration from the work of OpenAI through Xie's exposition. We acknowledge the Lean, Mathlib, lean4export and Nanoda contributors. Jonathon Sendall directed the research, selected the questions, adjudicated and integrated the results and carried out local verification executions. ChatGPT and Claude assisted mathematical exploration, proof development, formalisation and review; Gemini and Claude also reviewed the philosophical foundations. Claude proposed the paper-level rigidity argument in the collaborative review. These AI contributions are distinguished from proof-kernel checking and from independent human peer review. The present manuscript has not undergone independent human expert review. The review by Claude is collaborative, not an independent certification of the upstream Anthropic work. No endorsement by the upstream authors is implied. The published source package retains applicable upstream notices and identifies the extension sources and their modifications.
No personal verification or understanding claim beyond that confirmed by the author is made here.

\renewcommand{\refname}{References}

\end{document}